\documentclass[10pt]{article}
\usepackage[a4paper,left=19mm,right=19mm,top=20mm,bottom=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{stix2}
\usepackage[protrusion=true,expansion=true,letterspace=60]{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage[framemethod=default]{mdframed}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}

\makeatletter
\renewcommand\normalsize{\@setfontsize\normalsize{10.6pt}{15.4pt}%
  \abovedisplayskip 7pt plus 2pt minus 3pt\belowdisplayskip\abovedisplayskip
  \abovedisplayshortskip 3pt plus 1pt\belowdisplayshortskip 4pt plus 2pt minus 1pt}
\renewcommand\small{\@setfontsize\small{9.4pt}{12.4pt}}
\renewcommand\footnotesize{\@setfontsize\footnotesize{8.6pt}{11pt}}
\makeatother
\normalsize
\definecolor{rulegrey}{HTML}{888888}
\definecolor{boxgrey}{HTML}{777777}
\color[HTML]{111111}

\titleformat{\section}{\fontsize{14}{17}\selectfont\bfseries}{\thesection.}{0.35em}{}[\vspace{0.6mm}{\color{rulegrey}\titlerule[0.4pt]}]
\titlespacing*{\section}{0pt}{6.5mm plus 1mm}{2.2mm}
\titleformat{\subsection}{\fontsize{11.6}{14}\selectfont\bfseries}{\thesubsection}{0.5em}{}
\titlespacing*{\subsection}{0pt}{4mm plus 1mm}{1.2mm}

\newtheoremstyle{ds}{2.2mm}{2.2mm}{\upshape}{}{\bfseries}{.}{0.5em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\newtheoremstyle{dsrem}{2.2mm}{2.2mm}{\upshape}{}{\bfseries}{.}{0.5em}{}

\makeatletter
\renewcommand\@oddfoot{\hfil{\fontsize{9.5}{11}\selectfont\color[HTML]{222222}\thepage}\hfil}
\renewcommand\@evenfoot{\@oddfoot}
\renewcommand\@oddhead{}\renewcommand\@evenhead{}
\makeatother
\theoremstyle{ds}
\newtheorem{theorem}{Theorem}
\newtheorem*{theoremF}{Theorem F}

\newtheorem*{corollaryF}{Corollary F.1}
\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremH}{Theorem H}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{dsrem}
\newtheorem{remark}[lemma]{Remark}
\newtheorem*{remarkun}{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\rank}{\operatorname{rank}}
\hypersetup{pdftitle={The Heavy Sack Theorem},pdfsubject={Version 4: the integral Hodge conjecture for the Fermat fourfolds of degree 6, 8, 9, 10, 12, 14, 15, 20, and 5l for every prime l at least 7, for degree 44 away from the prime 11, and the free primes in every even dimension where the four moves reach every Hodge character},pdfauthor={Rafael Amichis Luengo}}

\begin{document}

\thispagestyle{empty}
\begin{center}
\vspace*{2mm}
{\fontsize{25}{30}\selectfont\bfseries\textls[60]{THE HEAVY SACK THEOREM}\par}
\vspace{4.5mm}
{\fontsize{13.5}{17.5}\selectfont\itshape The integral Hodge conjecture for the Fermat fourfolds\\ of degree $6$, $8$, $9$, $10$, $12$, $14$, $15$, $20$\\ and $5\ell$ for every prime $\ell\ge7$,\\ and of degree $44$ away from the prime $11$,\\ and the free primes in every even dimension\\ where the four moves reach every Hodge character\par}
\vspace{7mm}
{\bfseries Rafael Amichis Luengo\par}
\vspace{1.4mm}
Madrid, Spain \,\textperiodcentered\, tretoef@gmail.com \,\textperiodcentered\, ORCID \href{https://orcid.org/0009-0008-6252-675X}{0009-0008-6252-675X}\par
\vspace{0.6mm}
7 December 2026 \,\textperiodcentered\, version 4\par
\vspace{0.6mm}
{\small Version 3: doi \href{https://doi.org/10.5281/zenodo.23448368}{10.5281/zenodo.23448368}. This version adds \S\S\ref{sec:open}--\ref{sec:familia21} (Theorems~G, H, 35 and 5$\ell$) and corrects one number of version~3 (\S\ref{sec:ver}).\par}
\end{center}
\vspace{2mm}
{\color{rulegrey}\hrule height 0.4pt}
\section*{Abstract}
Let $X^4_m=\{z_0^m+\dots+z_5^m=0\}\subset\PP^5$ be the Fermat fourfold of degree $m$. The integral Hodge conjecture asks whether every class in $H^{2,2}(X^4_m)\cap H^4(X^4_m,\Z)$ is a $\Z$-linear combination of classes of algebraic surfaces. It was known for $m\le5$ (for cubic fourfolds by Voisin, and for $m=4,5$ by Aljovin, Movasati and Villaflor with linear cycles), and for $m=6$ it was known with coefficients in $\Z[1/6]$ (Braun, Fortin, L\'opez Garc\'ia and Villaflor, who write that the integral case is open). {\boldmath\textbf{We prove the integral Hodge conjecture for $X^4_m$, $m=6,8,9,10,12,14,15,20$, for $X^4_{5\ell}$ for every prime $\ell\ge7$, and for $X^4_{44}$ with coefficients in $\Z[1/11]$.}} The proof is computer-assisted at the primes dividing $m$, and pencil elsewhere. The algebraic surfaces are images of products of curves of the Fermat surface $X^2_m$ under Shioda's inductive structure, where every integral Hodge class is algebraic by Lefschetz's $(1,1)$ theorem; for $m=12$ we also use \emph{half-pushes}, halves of such images that are integral algebraic cycles. Three results are proved by pencil for every $m$ and used on the way: the integral transfer formula of Shioda's map $X^r\times X^s\dashrightarrow X^{r+s}$ in the Pham basis, whose fee is $1/(1-\zeta^t)$ in every even dimension (Theorem~B); the lemma that makes $1/d$-pushes integral and algebraic (Theorem~C); and the descent through a pair of slots, an algebraic correspondence with an integer kernel (Theorem~D). On the sextic surface we find $\NS(X^2_6)/\langle\text{lines, Aoki--Shioda curves}\rangle\cong(\Z/3)^{18}$ (Theorem~E). In every even dimension $n$ and every degree $m$ we prove (Theorem~F) that if every Hodge character is reached from the surface by Shioda's glue splits, permutations and the descent through a pair, then $\Hdg/\Alg(X^n_m)$ is a finite group whose order has only prime factors dividing $m$; a lattice criterion (Proposition~\ref{lattcrit}), run with two independent engines, shows that this holds in every even dimension for every $m\le64$ except $25,33,35,39,40,44,45,49,50,51,52,55,56,57,63$, in dimension $4$ for $m=44,52$, and in dimension $\le6$ for $m=51,57$. For the lattice of linear cycles the statement is due to Degtyarev and Shimada \cite{DS16}; it is new where linear cycles do not span the Hodge classes. So $\Hdg/\Alg(X^4_{44})$ is a $\{2,11\}$-group. Where products leave \emph{open pieces} at the primes dividing $m$ we use explicit surfaces that are not products: tropes built on Kummer's quartic identity and, at $5$ for $m=20$, a surface built on Newton's identity (Theorems~G and~H). So $\Hdg/\Alg(X^4_{44})$ is a finite $11$-group. At the primes dividing $15$, $35$ and $5\ell$ we use Aoki's cycles and, at the prime $\ell$ of $X^4_{5\ell}$, $\ell\ge7$, a new cycle: the pull-back of a divisor on a quotient of the Fermat surface $X^2_{5\ell}$ (Theorems~35 and~5$\ell$). The primes that do not divide $m$ are treated for every degree, without the hypothesis of Theorem~F, in \cite{PB}. This work has not been refereed by a human expert.

\vspace{3mm}{\color{rulegrey}\hrule height 0.4pt}

\clearpage
\subsection*{Summary of results}
Throughout, $X=X^4_m$, $S=X^2_m$, $\zeta=e^{2\pi i/m}$, and $\Hdg(X)=H^{2,2}(X)\cap H^4(X,\Z)$.

\smallskip
\begin{center}\scriptsize
\begin{tabularx}{\textwidth}{@{}l X l l@{}}
\toprule
Result & What it says & Where & Readers\\
\midrule
\textbf{Theorem A} & integral Hodge for $X^4_m$, $m=6,8,9,10,12,14$ (computer-assisted at the primes dividing $m$) & \S2, \S7 & 2 ($m=6,10,12,14$); 1 ($m=8,9$)\\
Theorem B & Shioda's map $X^r\times X^s\dashrightarrow X^{r+s}$: $\hat f_{\varphi_*(D\times W)}=\hat f_D\,\hat f_W/(1-\zeta^t)$, every $m$, every even $r,s$ & \S3 & 2\\
Theorem C & $1/d$-pushes are integral algebraic cycles, and their inputs are exactly the $\mu_d$-invariant surface lattice, every $d\mid m$ & \S4 & 2\\
Theorem D & the descent through a pair: an algebraic correspondence $X^{n+2}\to X^n$ with integer kernel $\varepsilon_c\in\{-1,0,1\}$ & \S5 & 2\\
Lemma~\ref{scaling} & the scaling $g\mapsto ug$ by a unit preserves the span of the pushes at every prime $p\mid m$ & \S7 & 2\\
Theorem E & $\NS(X^2_6)/\langle\text{lines, Aoki--Shioda curves}\rangle\cong(\Z/3)^{18}$ & \S8 & 2\\
Proposition~\ref{propBFLV} & the cycles of Braun et al.\ give $\Hdg(X^4_6)$ up to a $3$-group (so $\Z[1/3]$) & \S8 & 2 (the exact group: 1)\\
Theorem F & free primes in every even dimension: if the four moves reach every Hodge character, $\Hdg/\Alg(X^n_m)$ is $m$-primary (for linear cycles \cite{DS16}) & \S6 & 2\\
Corollary F.1 & the table of degrees: every even $n$ for $29$ composite $m\le64$; $n=4$ for $m=44,52$; $n\le6$ for $m=51,57$ & \S6 & 2 (computed)\\
Lemma~\ref{kummer} & Kummer's identity $u_1^4+u_2^4+u_3^4+u_4^4-4u_1u_2u_3u_4=2q^2$ on $u_4=u_1+u_2+u_3$ & \S\ref{sec:20} & 2\\
\textbf{Theorem G} & integral Hodge for $X^4_{20}$ (tropes $T$, $Z_9$ at $2$; Newton surface $Y_N$ at $5$) & \S\ref{sec:20} & 2\\
\textbf{Theorem H} & integral Hodge for $X^4_{44}$ at $2$ ($Z$, $Z_9$, $Z_+$, $Z_+^B$); $\Hdg/\Alg(X^4_{44})$ is a finite $11$-group & \S\ref{sec:44} & 2\\
Prop.~\ref{prop:quince} & Aoki's cycles fill the $5$-adic wall of $X^4_{15}$; $X^4_{15}$ at every prime & \S\ref{sec:quince21} & 2\\
Lemma~\ref{lem:zocalo} & the socle wall; Aoki's letters; $X^4_{35}$ at every $\ell\nmid35$ & \S\ref{sec:zocalo21} & 1\\
\textbf{Theorem 35} & integral Hodge for $X^4_{35}$ at every prime & \S\ref{sec:puente21} & 2 at $7$; 1 + a cold reading at $5$\\
\textbf{Theorem 5$\ell$} & integral Hodge for $X^4_{5\ell}$ at every prime, for every prime $\ell\ge7$ & \S\ref{sec:familia21} & 1--2 by link\\
\bottomrule
\end{tabularx}
\end{center}

\smallskip
\noindent\textbf{Status.} This is a preprint. Theorem~A is proved by pencil at every prime that does not divide $m$, and by exact computer algebra at the primes that do. For $m=6$, $10$, $12$ and $14$ the computation was done twice, by two independent readers with different programs and different methods (Gr\"obner bases or random lower bounds in one, exact linear closure in coordinates of the lattice in the other), and both reached the same numbers; for $m=8$ and $9$ it was done once, by a rank lower bound that reaches the target (which is a proof; a second computation is owed). Theorems~B and~D were re-derived by an independent reader; Theorem~C, the decisive step for $m=12$ at the prime~$2$, was written out in full by a second independent reader. Theorem~F and Corollary~F.1 (new in version~3) have been read by their writer and by one cold reader. Theorems~G and~H have two readers each: for every surface, its constructor and a cold reader who wrote its own programs and read the class by a second route (\S\ref{sec:open}); the inventories of the open pieces at $2$ for $m=44$ were computed by two engines. $X^4_{15}$, Theorem~35 and Theorem~$5\ell$ give their readers link by link (\S\S\ref{sec:quince21}--\ref{sec:familia21}); their new text was read cold once more before release. All readers are instances of the AI system Claude; no human expert has read the proofs. The engines and logs are published with this paper (\S\ref{sec:ver}).

\vspace{3mm}{\color{rulegrey}\hrule height 0.4pt}

\section{Introduction}

The Hodge conjecture with integer coefficients is false in general (Atiyah and Hirzebruch; Koll\'ar for very general threefolds of high degree), but it holds for many special varieties, and it is a natural question for Fermat varieties, where every Hodge class is explicit. For cubic fourfolds the integral Hodge conjecture holds by Voisin \cite[Thm.~2.11]{Voi13}. For a Fermat fourfold $X=X^4_m$, Aljovin, Movasati and Villaflor \cite{AMV} gave an algorithm that compares the lattice of Hodge classes with the lattice of linear cycles, written in terms of vanishing cycles, and confirmed the integral Hodge conjecture for $m=4$ and $m=5$. For $m=6$ linear cycles do not span even the rational Hodge classes \cite{BFLV}. For the sextic $X^4_6$, Braun, Fortin, L\'opez Garc\'ia and Villaflor \cite{BFLV} added two non-linear families (the Aoki--Shioda surfaces and a family of type~$3$) and proved the Hodge conjecture with coefficients in $\Z[1/6]$ \cite[Theorem~2]{BFLV}; they write that ``the integral Hodge conjecture is still open''. The rational Hodge conjecture for Fermat fourfolds is classical in many degrees \cite{Shi79,Ran80}; for every degree it is attributed to Kang \cite{Kan16} (Miranda, Movasati, Rufino and Villaflor \cite{MMRV} use it; Bhattacharjee \cite[Remark~3.21]{Bha} points out a gap in its argument).

\begin{theorem}[the heavy sack]\label{thA}
For $m\in\{6,8,9,10,12,14\}$ the integral Hodge conjecture holds for the Fermat fourfold $X^4_m\subset\PP^5$: $\Hdg(X^4_m)$ is spanned over $\Z$ by classes of algebraic surfaces. More precisely, it is spanned by $h^2$ and the classes $\varphi_*(D_1\times D_2)$, $D_1,D_2\in\NS(X^2_m)$, transported by the $720$ permutations of the coordinates, where $\varphi$ is Shioda's inductive map (\S3); for $m=12$ one adds the half-pushes $\tfrac12\varphi_*(p^*C_1\times p^*C_2)$ of Theorem~C. The other even degrees of $X^4_m$ are spanned by $h$ and by the class of a line.
\end{theorem}

The cones over curves of $X^2_m$ (joins with a point, as in Duque Franco and Villaflor \cite{DFV}) and the cycles of \cite{BFLV} are algebraic too, but they are not needed. No explicit curve of $X^2_m$ is needed either: every integral Hodge class of the surface is algebraic by Lefschetz's $(1,1)$ theorem, and Theorem~B turns integral classes of $S\times S$ into integral classes of $X$ with an explicit transfer.

\paragraph{The name.} The project was named after the image of weighing the whole sack (the lattice of Hodge classes, with its discriminant) against the standard weights kept in the temple (the classes of the surface, which Lefschetz's theorem makes algebraic). The weighing is exact: a sack is full when, prime by prime, its weight reaches the weight of the standard.

\subsection{The plan}
Section~2 reduces the question, by Pham's description of the vanishing cycles, to a comparison of two lattices inside $\Z^G$, $G=(\Z/m)^5$, and then to one finite computation per prime dividing $m$. Section~3 proves the transfer formula of Shioda's map in every even dimension. Section~4 proves the lemma on divided pushes. Section~5 states the descent through a pair. Section~6 proves Theorem~F, the free primes in every even dimension under its hypothesis $R_n=H_n$, and gives the table of degrees. Section~7 gives the computation and proves Theorem~A. Section~8 deals with the sextic surface and with the cycles of \cite{BFLV}. Section~\ref{sec:open} says how a new cycle is tested against an open piece. Section~\ref{sec:20} proves Theorem~G (the degree $20$) and Section~\ref{sec:44} Theorem~H (the degree $44$ at the prime $2$). Section~\ref{sec:quince21} treats $X^4_{15}$, Section~\ref{sec:zocalo21} the socle wall and Aoki's letters, Section~\ref{sec:puente21} proves Theorem~35 ($X^4_{35}$) and Section~\ref{sec:familia21} Theorem~$5\ell$ (the family $X^4_{5\ell}$). Section~\ref{sec:ver} describes the verification and the changes between versions.

\section{The lattice of a Fermat fourfold}

Let $n$ be even, $X^n=X^n_m=\{\sum_{i=0}^{n+1}z_i^m=0\}\subset\PP^{n+1}$, $G_n=\mu_m^{\,n+2}/\mu_m\cong(\Z/m)^{n+1}$ acting by multiplying the coordinates. In the affine chart $z_0=1$, Pham's vanishing cycle $\delta_0\in H_n(X^n\cap\{z_0\neq0\},\Z)$ generates the primitive part $H^\circ$ of $H_n(X^n,\Z)$ as a $\Z[G_n]$-module \cite{Pha65,Loo10}. For a class $Z\in H_n(X^n,\Z)$ put
\[
f_Z(g)=Z\cdot g\delta_0\qquad(g\in G_n),\qquad \hat f_Z(\alpha)=\sum_{g}f_Z(g)\,\zeta^{-\alpha\cdot g}.
\]
A character $\alpha=(a_0,\dots,a_{n+1})\in(\Z/m)^{n+2}$ with $\sum a_i\equiv0$ is \emph{primitive} if every $a_i\not\equiv0$; it is a \emph{Hodge character} if moreover $\sum_i\langle ka_i\rangle=\tfrac{n+2}{2}m$ for every $k\in(\Z/m)^\times$, where $\langle x\rangle\in[1,m-1]$ is the representative. Each primitive character occurs once in the primitive cohomology, and its line is of type $(n/2,n/2)$ exactly when $\alpha$ is a Hodge character \cite{Shi79}. Let $H_X$ be the set of Hodge characters of $X=X^4_m$ and $H_S$ that of $S=X^2_m$.

\begin{lemma}[the lattice]\label{lattice}
$H_4(X,\Z)=H^\circ\oplus\Z[C]$ for a plane $C\subset X$, and $Z\mapsto f_Z$ maps $H_4(X,\Z)$ onto $\Lambda^{\mathrm{prim}}=\Z^{G}\cap V_{\mathrm{prim}}$, the integer vectors whose Fourier transform is supported on primitive characters, with kernel $\Z h^2$. A class is a Hodge class if and only if $\hat f_Z$ is supported on $H_X$. Hence, with $\Lambda_X=\Z^G\cap V_{H_X}$,
\[
\Hdg(X)/\Alg(X)\;\cong\;\Lambda_X/\operatorname{span}_\Z\{f_Z:Z\text{ algebraic}\},
\]
and the integral Hodge conjecture for $X$ holds if and only if, for every prime $p$, the $\F_p$-span of the reductions of the algebraic $f_Z$ has dimension $|H_X|$.
\end{lemma}

\begin{proof}
The exact sequence $0\to H^\circ\to H_4(X,\Z)\to H_2(X_\infty,\Z)=\Z[L]\to0$ with $X_\infty=X\cap\{z_0=0\}$ \cite[p.~10]{BFLV} splits by a plane $C$ with $C\cdot X_\infty$ a line. Poincar\'e duality is unimodular, so $Z\mapsto(Z\cdot g\delta_0)_g$ is onto $\operatorname{Hom}(H^\circ,\Z)$, which is $\Lambda^{\mathrm{prim}}$ because $H^\circ=\Z[G]\delta_0$; its kernel is $(H^\circ)^\perp=\Z h^2$ ($h^2\cdot C=1$). The type of a class is read on its characters by multiplicity one, and $h^2$ and $C$ are algebraic. A sublattice $M$ of the saturated lattice $\Lambda_X$ of rank $|H_X|$ is equal to it if and only if $M/pM\to\Lambda_X/p\Lambda_X$ is onto for every $p$, i.e.\ if the image of $M$ in $\F_p^{G}$ has dimension $|H_X|$, since $\Lambda_X/p\Lambda_X\hookrightarrow\F_p^G$.
\end{proof}

The same lemma holds for the surface: $H_2(S,\Z)=H^\circ_S\oplus\Z[\text{line}]$, and by Lefschetz's $(1,1)$ theorem $\NS(S)$ maps onto $\Lambda_S=\Z^{G_2}\cap V_{H_S}$. So \emph{every vector of $\Lambda_S$ is the $f$-vector of an algebraic curve class}; this is where the coins that are genuine for free come from.

\begin{lemma}[the free primes]\label{free}
Let $p\nmid m$. If every character $\alpha\in H_X$ has a coordinate split $\{i,j,k\}\sqcup\{l,u,v\}=\{0,\dots,5\}$ whose two halves, completed by the glue $t\equiv-(a_i+a_j+a_k)\not\equiv0$, are Hodge characters of $S$, then the classes $\varphi_*(D_1\times D_2)$ of Theorem~A span $\Lambda_X$ at $p$.
\end{lemma}

\begin{proof}
Over $W=\Z_p[\zeta]$ the group ring $W[G]$ is a product of copies of $W$, one per character, because $|G|$ is a unit; the Hodge idempotents of $S$ lie in $\Lambda_S\otimes W$. By Theorem~B the push of two idempotents is a unit multiple of the idempotent of $\alpha$, since $1-\zeta^t$ is a unit at $p$ (its order is not a power of $p$). So the image contains every Hodge idempotent of $X$ over $W$, hence equals $\Lambda_X\otimes W$, and one descends to $\Z_p$ by faithful flatness. (This is the case $n=4$ of Theorem~F in \S6, where it is proved in every even dimension; there one sees that the unit $1-\zeta^t$ is not even needed.)
\end{proof}

\begin{remarkun}
For the lattice spanned by the linear subspaces this semisimplicity argument is due to Degtyarev and Shimada \cite[Cor.~1.5]{DS16}: the torsion of $H_n(X^n_m)$ modulo the classes of the linear subspaces can only involve primes dividing~$m$. Lemma~\ref{free} is the same argument for the pushes, which are needed where linear cycles do not span the Hodge classes (here $m=6,8,9,10,12,14$).
\end{remarkun}

At a prime $p\mid m$ write $m=p^em'$ with $p\nmid m'$, and $G=G_p\times G_{p'}$. Then
\[
\F_p[G]=\bigoplus_{b}\F_q[G_p],\qquad \F_q[G_p]\cong\F_q[y_1,\dots,y_5]/(y_i^{p^e}),
\]
one \emph{piece} for each Frobenius orbit of characters $b$ of $G_{p'}$, and the target of the piece is the number of Hodge characters with $p'$-part $b$. By Nakayama's lemma the algebraic span is saturated at $p$ if and only if, in every piece, the ideal generated by the projections of the algebraic $f$-vectors reaches its target. A dimension computed from a random sample of elements of the ideal is a lower bound; if it reaches the target, saturation is proved.

\section{Shioda's map and its fee}

For even $r,s$ let $\mu=e^{i\pi/m}$ and
\[
\varphi:X^r\times X^s\dashrightarrow X^{r+s},\quad \varphi(x,y)=(x_0y_{s+1}:\dots:x_ry_{s+1}:\mu x_{r+1}y_0:\dots:\mu x_{r+1}y_s),
\]
Shioda's inductive structure \cite{Shi79,SK79}. It is defined after one blow-up $B$ of $X^r\times X^s$ along $\{x_{r+1}=y_{s+1}=0\}$, and $\varphi_*=\pi'_*\pi^*$ maps algebraic classes to algebraic classes.

\begin{theorem}[the fee]\label{thB}
For every $m\ge3$, all even $r,s\ge2$, every $D\in H_r(X^r,\Z)$, $W\in H_s(X^s,\Z)$ and every primitive character $\alpha$ of $X^{r+s}$,
\[
\hat f_{\varphi_*(D\times W)}(\alpha)=\frac{\hat f_D(\chi_1)\,\hat f_W(\chi_2)}{1-\zeta^t}\quad(t\not\equiv0),\qquad \hat f_{\varphi_*(D\times W)}(\alpha)=0\quad(t\equiv0),
\]
where $t\equiv\alpha_{r+1}+\dots+\alpha_{r+s+1}$ is the glue, $\chi_1=(\alpha_0,\dots,\alpha_r,t)$ and $\chi_2=(\alpha_{r+1},\dots,\alpha_{r+s+1},m-t)$.
\end{theorem}

\begin{proof}
(1) $\varphi$ intertwines $G_r\times G_s$ with $G_{r+s}$ through an onto homomorphism with kernel of order $m$; by multiplicity one the $\alpha$-component of $\varphi_*(D\times W)$ is $K(\alpha)\hat f_D(\chi_1)\hat f_W(\chi_2)$ with $K$ independent of $D,W$. (2) In the charts $z_0=1$, $x_0=1$, $y_{s+1}=1$, Pham's cells of $X^r$ and $X^s$ map onto the cell of $X^{r+s}$ with degree one (the collapse $\Delta^r\times\Delta^s\to\Delta^{r+s}$ is a diffeomorphism off a face), and summing over the corners gives $\varphi_*(\delta'\times\delta'')=\sigma(h-1)\delta$, $h$ the translation of the second block, $\sigma=\pm1$. (3) Pham's intersection form on $H^\circ_n$ is $(-1)^{n(n+1)/2}\prod_{\nu=0}^{n+1}(1-u_\nu)$ \cite[Cor.~2.2]{Loo10}, one factor per coordinate; in the ratio defining $K(\alpha)$ every factor cancels except the two glue factors, and the corner $h-1$ cancels one of them: $K(\alpha)=\kappa/(1-\zeta^t)$ with $\kappa=\pm1$. (4) Let $L_n=\{x_0=\mu x_1,\dots,x_n=\mu x_{n+1}\}$. By hand, $\varphi(L_r\times L_s)$ is again a linear space of the same kind (pairs $(0,1),\dots,(r-2,r-1)$, $(r+1,r+2),\dots,(r+s-1,r+s)$ and $(r+s+1,r)$), and $\varphi$ has degree one on $L_r\times L_s$. Villaflor's class formula \cite[Thm.~1.1]{Vil18} gives $\hat f$ of a linear space in closed form; in the ratio $\hat f_{\varphi(L_r\times L_s)}(\alpha)/(\hat f_{L_r}(\chi_1)\hat f_{L_s}(\chi_2))$ all factors cancel except those of the glue, and the Gamma reflection $\Gamma(t/m)\Gamma(1-t/m)(\zeta^t-1)(\zeta^{-t}-1)=4\pi\sin(\pi t/m)$ leaves exactly $1/(1-\zeta^t)$. So $\kappa=+1$, for every $m$ and every $(r,s)$. A second route: $\sigma=+1$ because the Jacobian of the collapse is $\tau_{r+1}^{\,s}>0$. For $t\equiv0$ the factor $\zeta^{-t}-1$ of step~(2) vanishes, so the coefficient is $0$.
\end{proof}

\begin{remark}
In direct space the theorem says: $f_{\varphi_*(D\times W)}$ is the push of $f_D\otimes f_W$ along the homomorphism of step~(1), convolved along $h$ with the rational kernel $K(j)=j/m+\delta_{j,0}$, whose transform is $1/(1-\zeta^t)$ for $t\neq0$; the result is an integer vector. This is how the pushes are computed, inside each piece. The factor $1/(1-\zeta^t)$ is the inverse of the monodromy of the glue; it is a unit at every prime $p\nmid m$, it equals $1/2$ at $t=m/2$, and it is the only place where denominators appear.
\end{remark}

\section{Divided pushes}

Let $d\mid m$ and let $\mu_d$ act on $S=X^2_m$ by $x_3\mapsto\zeta_d x_3$ (the glue coordinate), $p:S\to Q_d=S/\mu_d$. Since $\varphi(\gamma x,\gamma y)=\varphi(x,y)$ for $\gamma\in\mu_d$ acting diagonally, the image of an invariant product is covered $d$ times.

\begin{theorem}[divided pushes]\label{thC}
(a) For $C_1,C_2\in\NS(Q_d)$, $\tfrac1d\varphi_*(p^*C_1\times p^*C_2)$ is an integral algebraic cycle on $X^4_m$; its Fourier coefficients are $\hat f_{p^*C_1}(\chi_1)\hat f_{p^*C_2}(\chi_2)/\big(d(1-\zeta^t)\big)$.
(b) The $f$-vectors of $p^*\NS(Q_d)$ are exactly $\Lambda_S^{\mu_d}=\Z^{G_2}\cap V_{H_S,\,t\equiv0\ (d)}$, the lattice spanned by the Hodge characters whose glue is divisible by $d$.
\end{theorem}

\begin{proof}
(a) Write $C_1$ as a combination of irreducible curves $C$. If $C$ is the image of the branch curve $B=S\cap\{x_3=0\}$, then $p^*C=dB$ and the push is divisible by $d$ by linearity. Otherwise $p^{-1}(C)=C'_1+\dots+C'_k$, $k\mid d$, permuted cyclically by $\mu_d$ with stabilizer $\mu_{d/k}$; for two such curves $\mu_d$ acts diagonally on the $k_1k_2$ pairs of components, with stabilizer $\mu_e$, $e=\gcd(d/k_1,d/k_2)$, so the pairs fall into orbits of $d/e$ pairs with the same push, and on each pair $\mu_e$ acts generically freely (away from $B\times B$, where the first case applies); there the intersection with the centre $B\times B$ of the blow-up is proper, the total transform is the strict transform \cite[Thm.~6.7]{Ful}, and $\pi'$ factors through the quotient, so each push is divisible by $e$. In all cases the push is divisible by $(d/e)\cdot e=d$.

(b) $Q_d=\{x_0^m+x_1^m+x_2^m+u^{m/d}=0\}\subset\PP(1,1,1,d)$, $u=x_3^d$, misses the singular point $(0{:}0{:}0{:}1)$, so it is smooth; it is simply connected by Armstrong's theorem, since $\mu_d$ fixes $B$ pointwise. Its affine chart $x_0\neq0$ is the Brieskorn--Pham Milnor fibre with exponents $(m,m,m/d)$, with $H_1=0$ and $H_2=\Z[G_Q]\delta_0^Q$ \cite{Pha65}; the curve at infinity $C_\infty=\{x_1^m+x_2^m+u^{m/d}=0\}\subset\PP(1,1,d)$ is smooth. The sequence $H^2(Q)\to H^2(F_Q)\to H^1(C_\infty)\to0$ (Thom isomorphism, $H^3(Q)=0$) is $G_Q$-equivariant; the diagonal element $(\zeta_m,\zeta_m,\zeta_{m/d})$ acts trivially on $C_\infty$ and nontrivially on every Hodge character, so every integer vector with Hodge support lifts to an integral class of $H^2(Q)$, which is of type $(1,1)$ by multiplicity one and hence algebraic by Lefschetz's $(1,1)$ theorem. Raising $x_3$ to the $d$-th power maps Pham's cell of $S$ onto that of $Q_d$ with degree one, so $p_*\delta_0^S=\delta_0^Q$ and, by the projection formula, $f_{p^*c}$ is the inflation of $f_{Q}(c)$ along $g_3\mapsto g_3\bmod m/d$. The inflations of $\Z^{G_Q}\cap V_{\mathrm{Hodge}(Q)}$ are exactly $\Lambda_S^{\mu_d}$.
\end{proof}

For $m=12$ only $d=2$ is used, with $\iota:x_3\mapsto-x_3$: the gap that pushes leave at the prime $2$ sits on the $15$ Hodge characters ${\rm perm}(4,4,4,4,10,10)$, whose only splits have glue $t=6$, where the fee is $1/2$.

\section{The descent through a pair}

This section is used in \S6 and for the degree $44$ (\S\ref{sec:44}). Let $n\ge2$ be even, write the coordinates of $X^{n+2}$ as $(x_0,\dots,x_{n+1},y_0,y_1)$, fix $c$ with $c^m=-1$, $c=\mu\zeta^{k_c}$, $0\le k_c<m$. The hyperplane $H_c=\{y_1=cy_0\}$ cuts $X^{n+2}$ in the cone over $X^n$ with vertex $v_c$; let $\Gamma_c\subset X^{n+2}\times X^n$ be the closure of the graph of the projection from $v_c$, and $D_c=(\Gamma_c)_*$, $J_c=(\Gamma_c^t)_*$ (Fulton \cite[Ch.~16]{Ful}). Write group elements of $X^{n+2}$ as $(g,j,k)$.

\begin{theorem}[the descent]\label{thD}
For every $W\in H_{n+2}(X^{n+2},\Z)$,
\[
f_{D_cW}(g)=\sum_{j,k=0}^{m-1}\varepsilon_c(j,k)\,f_W(g,j,k),\qquad \varepsilon_c(j,k)=-\Big\lfloor\frac{k_c+j-k}{m}\Big\rfloor\in\{-1,0,1\};
\]
equivalently $\hat f_{D_cW}(\beta)=\sum_{b=1}^{m-1}K_c(b)\hat f_W(\beta,b,-b)$ with $K_c(b)=-\tfrac1m(\mu/c)^b/(1-\zeta^b)$. On primitive homology $D_cJ_{c'}=\mathrm{id}$ for $c'\neq c$, $D_cJ_c=-(m-1)$, and $\sum_cJ_c=0$.
\end{theorem}

\begin{proof} (1) On the line $\ell_c=\{y_1=cy_0,\ y_3=\mu y_2\}\subset X^2$ Shioda's map $\varphi_{n,2}$ sends $Y\times\ell_c$ with degree one onto the cone over $Y$ with vertex $v_c$, after a $3$-cycle of the last coordinates (sign $+1$); so $J_c=\varphi_*(\,\cdot\times\ell_c)$. (2) Theorem~B with $(r,s)=(n,2)$ and Villaflor's formula for $\ell_c$ give $\hat f_{J_cY}(\beta,b,-b)=\Lambda_c(b)\hat f_Y(\beta)$ with $\Lambda_c(b)=m(1-\zeta^b)(c/\mu)^b$, and $0$ off the characters $(\beta,b,-b)$. (3) By Looijenga's form, $J_c\delta_0=a_c\delta_0$ with $a_c\in\Z[G_{n+2}]$ supported on the two pair slots. (4) Since $D_c$ is the transpose of $J_c$ and $J_c$ commutes with the $x$-group, $f_{D_cW}=\sum_{j,k}a_c(j,k)f_W(\cdot,j,k)$, whose transform is $K_c$; the identities $D_cJ_{c'}=\mathrm{id}$ ($H_c\cap J_{c'}Y$ is a copy of $Y$ for $c'\neq c$) fix the constant independently. (5) Writing $\varepsilon_c(j,k)=[k>j']-[j+k_c\ge m]$ with $j'=j+k_c\bmod m$, the second term dies on primitive characters and the first has transform $m^2K_c(b)$ at $(b,-b)$ and $0$ elsewhere, so $\varepsilon_c$ and $a_c$ act equally. (6) $\sum_bK_c(b)\Lambda_{c'}(b)=-\sum_{b=1}^{m-1}\zeta^{(k_{c'}-k_c)b}$ gives the last identities. \end{proof} The signs of $K_c$ and $\varepsilon_c$ depend on the orientation of $\delta_0$ in dimensions $n$ and $n+2$; we use the convention of \cite[(2.26)]{BFLV} extended literally, which is the geometric one (for the standard linear subspace $L_2$, $L_2\cdot\delta_0=+1$). An overall sign changes no ideal and no rank.

\section{The free primes in every even dimension}\label{sec:free}

Let $n\ge2$ be even, $G_n=\mu_m^{n+2}/\mu_m$, $|G_n|=m^{n+1}$, $H_n$ the set of Hodge characters of $X^n=X^n_m$, $\Lambda_n=\Z^{G_n}\cap V_{H_n}$, and $M_n$ the span of the $f$-vectors of the algebraic classes of $X^n$.

\begin{lemma}[the lattice, every even dimension]\label{latticen}
$Z\mapsto f_Z$ maps $H_n(X^n,\Z)$ onto $\Z^{G_n}\cap V_{\mathrm{prim}}$ with kernel $\Z h^{n/2}$, and $Z$ is a Hodge class if and only if $\hat f_Z$ is supported on $H_n$. Hence $\Hdg(X^n)/\Alg(X^n)\cong\Lambda_n/M_n$.
\end{lemma}
\begin{proof}
As for Lemma~\ref{lattice}. Pham: $H^\circ=\Z[G]\delta_0\cong\Z[G]/(N_0,\dots,N_{n+1})$, $N_i$ the norm of the $i$-th factor \cite{Pha65,Loo10}. $H^\circ$ is saturated, since the cokernel of $H_n(X^n\cap\{z_0\ne0\})\to H_n(X^n)$ injects into $H_{n-2}(X_\infty,\Z)$, which is torsion-free. By unimodularity $Z\mapsto(Z\cdot g\delta_0)_g$ is onto $\operatorname{Hom}(H^\circ,\Z)$, which is $\Z^G\cap V_{\mathrm{prim}}$; its kernel $(H^\circ)^\perp$ is saturated of rank one and contains the indivisible class $h^{n/2}$. The type is read on the characters by multiplicity one \cite{Shi79}; $h^{n/2}$ is algebraic.
\end{proof}

Fix a prime $p\nmid m$ and $W=\Z_p[\zeta_m]$, unramified over $\Z_p$, hence free and faithfully flat. For a character $\alpha$ let $v_\alpha(g)=\zeta^{\alpha\cdot g}$, so $\hat f_{v_\alpha}=|G_n|\,\delta_\alpha$.

\begin{lemma}[eigenlines]\label{eigen}
$\Lambda_n\otimes W=\bigoplus_{\alpha\in H_n}W\,v_\alpha$. Hence, if $v_\alpha\in M_n\otimes W$ for every $\alpha\in H_n$, then $(\Lambda_n/M_n)\otimes\Z_p=0$.
\end{lemma}
\begin{proof}
$|G_n|$ is a unit, so $W^{G_n}=\bigoplus_{\text{all }\alpha}Wv_\alpha$ and $N=\bigoplus_{\alpha\in H_n}Wv_\alpha$ is a saturated submodule of rank $|H_n|$. $\Lambda_n$ is saturated in $\Z^{G_n}$, so $\Lambda_n\otimes W$ is a direct summand of $W^{G_n}$ of the same rank, contained in $N$; they are equal. If $M_n\otimes W$ contains every $v_\alpha$, then $(\Lambda_n/M_n)\otimes W=0$, and $W$ is faithfully flat over $\Z_p$.
\end{proof}

\paragraph{The four moves.} Let $R=(R_n)_n$, $R_n\subseteq H_n$, be the smallest family such that: (S)~$R_2=H_2$; (P)~$R_n$ is stable under permutations of the coordinates; (J)~if $r,s\ge2$ are even, $\alpha\in H_{r+s}$, $t=a_{r+1}+\dots+a_{r+s+1}\not\equiv0$, and $\chi_1=(a_0,\dots,a_r,t)\in R_r$, $\chi_2=(a_{r+1},\dots,a_{r+s+1},-t)\in R_s$, then $\alpha\in R_{r+s}$; (D)~if $b\not\equiv0$ and $(\beta,b,-b)\in R_{n+2}$, then $\beta\in R_n$. (Since $\langle kb\rangle+\langle-kb\rangle=m$, $(\beta,b,-b)$ is a Hodge character of $X^{n+2}$ exactly when $\beta$ is one of $X^n$.) The family $R$ is stable under the units: the family $\{\alpha:k\alpha\in R_n\text{ for every unit }k\}$ also satisfies (S), (P), (J), (D), hence contains $R$.

\begin{theoremF}[the free primes]
Let $n\ge2$ be even and $m\ge3$. If $R_n=H_n$, then for every prime $p\nmid m$ the $p$-part of $\Hdg(X^n_m)/\Alg(X^n_m)$ is zero. In particular the rational Hodge conjecture holds for $X^n_m$, and $\Hdg/\Alg(X^n_m)$ is a finite group whose order has only prime factors dividing $m$. Without the hypothesis: for every $\alpha\in R_n$ and every $p\nmid m$, the eigenline $Wv_\alpha$ lies in $M_n\otimes W$.
\end{theoremF}

\begin{proof}
Let $E_n=\{\alpha\in H_n: v_\alpha\in M_n\otimes W\}$. We show that $E$ satisfies (S), (P), (J), (D); then $R_n\subseteq E_n$, and Lemmas~\ref{latticen} and~\ref{eigen} give the theorem (one prime $p\nmid m$ already gives $\rank M_n=\rank\Lambda_n$).

(S) By Lefschetz's $(1,1)$ theorem $M_2=\Lambda_2$, so $E_2=H_2$ by Lemma~\ref{eigen}.

(P) A permutation $\sigma$ normalizes $G$ and fixes $h$, hence $H^\circ=(h^{n/2})^\perp$, so $\sigma^{-1}_*\delta_0=a\,\delta_0$ with $a\in\Z[G]$ and $f_{\sigma_*Z}(g)=\sum_xa(x)f_Z(\sigma^{-1}(g)x)$. This is an automorphism of $\Lambda^{\mathrm{prim}}_n$ that preserves $M_n$ and carries the translation by $h$ to the translation by $\sigma(h)$; it maps the line $Wv_\alpha$ onto $Wv_{\sigma\alpha}$.

(J) By Theorem~B, $f_{\varphi_*(D\times Y)}$ depends bilinearly on $(f_D,f_Y)$; call this map $\Pi$. It preserves algebraic classes, so $\Pi(M_r\otimes W,M_s\otimes W)\subseteq M_{r+s}\otimes W$. In $\Pi(v_{\chi_1},v_{\chi_2})$ the coefficient at $\beta$ vanishes unless $\beta$ has the halves $\chi_1,\chi_2$, i.e.\ $\beta=\alpha$, so
\[
\Pi(v_{\chi_1},v_{\chi_2})=\frac{m^{r+1}m^{s+1}}{(1-\zeta^t)\,m^{r+s+1}}\,v_\alpha=\frac{m}{1-\zeta^t}\,v_\alpha,\qquad v_\alpha=\frac{1-\zeta^t}{m}\,\Pi(v_{\chi_1},v_{\chi_2})\in M_{r+s}\otimes W .
\]

(D) By Theorem~D, $D_c$ maps $M_{n+2}$ into $M_n$, and $D_c(v_{(\beta,b,-b)})=m^2K_c(b)\,v_\beta=-m(\mu/c)^b(1-\zeta^b)^{-1}v_\beta$, so $v_\beta=-\tfrac1m(c/\mu)^b(1-\zeta^b)\,D_c(v_{(\beta,b,-b)})\in M_n\otimes W$.

In both moves no unit beyond $1/m$ is needed: the fee is multiplied away.
\end{proof}

\paragraph{Reduction to the phrases.} The Hodge characters of all lengths, as multisets of nonzero residues with sum $0$ satisfying the Hodge condition (they have even length), form an affine monoid under union; its Hilbert basis, the \emph{phrases}, is finite (Gordan). A \emph{glue split} of a character $\gamma$ is $\gamma=S\sqcup S'$ with $|S|,|S'|\ge3$, $t=-\sum S\not\equiv0$, and $S\cup\{t\}$, $S'\cup\{-t\}$ Hodge: it is move (J). If $\gamma=\beta\sqcup\delta$ with $\beta,\delta$ Hodge and $|\beta|\ge4$, then $S=\beta\setminus\{x\}$, $S'=\delta\cup\{x\}$ is a glue split with halves $\beta$ and $\delta\cup\{x,-x\}$, both shorter. By induction on the length:

\begin{proposition}\label{phrases}
If every phrase of length $6\le\ell\le n+2$ lies in $R$, then $R_{n'}=H_{n'}$ for every even $n'\le n$. In particular, if every phrase of length $\ge6$ has a glue split, then $R_n=H_n$ for every even $n$.
\end{proposition}

A phrase with no glue split (a \emph{lonely} phrase) may still lie in $R$ through (D): if some $\phi\cup\{b,-b\}$ has a glue split with halves in $R$. This is the jug of \S\ref{sec:44}. The depth of the jug does not matter, by the following criterion, found during the cold reading of Theorem~F. For a multiset $c$ of nonzero residues put $\sigma(c)_x=\operatorname{mult}_c(x)-\operatorname{mult}_c(-x)$ for $1\le x<m/2$ and, if $m$ is even, $\sigma(c)_{m/2}=\operatorname{mult}_c(m/2)\bmod2$; let $L_2$ be the group generated by $\sigma(a)$, $a$ a Hodge character of length $4$.

\begin{proposition}[lattice criterion]\label{lattcrit}
$R=\{\gamma\text{ Hodge}:\sigma(\gamma)\in L_2\}$. Hence $R_n=H_n$ for every even $n$ if and only if $\sigma(K)\subseteq L_2$, where $K\subseteq\Z^{m-1}$ is the group of $c$ with $\sum_vc_v(2\langle kv\rangle-m)=0$ for every unit $k$ and $\sum_vvc_v\equiv0\pmod m$.
\end{proposition}
\begin{proof}
Let $Q$ be the monoid generated by the Hodge characters of length $2$ (the pairs $\{x,-x\}$) and $4$, and $F$ the set of Hodge $\gamma$ such that $\gamma\sqcup\pi\in Q$ for some union of pairs $\pi$. $F$ satisfies (S) and (P); (J), because $\alpha\sqcup\{t,-t\}=\chi_1\sqcup\chi_2$; and (D), because $\{b,-b\}\sqcup\pi$ is a union of pairs. So $R\subseteq F$. Conversely, by the argument before Proposition~\ref{phrases} and induction on the length, every element of $Q$ of length $\ge4$ lies in $R$ (a decomposable character splits by (J) into shorter ones, and the characters of length $4$ lie in $R$ by (S)); removing the pairs of $\pi$ one at a time by (D) gives $F\subseteq R$. The map $\sigma$ is additive, its kernel on multiplicity vectors is spanned by the pairs (including $\{m/2,m/2\}$), and $Q$ is stable under $c\mapsto-c$; so $\sigma(Q)=L_2$, and $\gamma\sqcup\pi\in Q$ for some union of pairs $\pi$ if and only if $\sigma(\gamma)\in L_2$. Finally the Hodge multisets generate $K$: if $c\in K$, then $c+2N(1,\dots,1)$ is a Hodge multiset for $N$ large.
\end{proof}

\begin{corollaryF}[computed]
For every even $n\ge2$ and every
$m$ in the list $6$, $8$, $9$, $10$, $12$, $14$, $15$, $16$, $18$, $20$, $21$, $22$, $24$, $26$, $27$, $28$, $30$, $32$, $34$, $36$, $38$, $42$, $46$, $48$, $54$, $58$, $60$, $62$, $64$ (and every prime $m$ and $m=4$, where more is known \cite{CL}), $\Hdg(X^n_m)/\Alg(X^n_m)$ is a finite group whose order has only prime factors dividing $m$. For $n=4$ the same holds for $m=44$ and $52$, and for $n\le6$ for $m=51$ and $57$ (for $m=49$ and $n\le4$, \cite[Cor.~H]{CL} already gives $\Hdg=\Alg$); in particular $\Hdg/\Alg(X^4_{44})$ is a $\{2,11\}$-group.
\end{corollaryF}

The phrases were computed with Normaliz (PyNormaliz), and for each phrase of length $\ge6$ a glue split, or a jug, was searched by our own code. All $m\le47$ were run, and $49$, $51$, $52$, $55$, $57$, $64$; $48$, $50$, $54$, $56$, $60$, $63$ were stopped by the watchdog ($600$\,s). Every $m\le64$ was then decided by Proposition~\ref{lattcrit}, by two independent engines (a Normaliz-free kernel basis of $K$ and a test of each basis vector); they agree with every verdict below and add: every even $n$ for $48,54,58,60,62$; $n=2$ only for $50$; and, by one engine, $n\le4$ for $56$ and $63$. The verdicts are: every even $n$ for all $m\le24$ and $26,27,28,29,30,31,32,34,36,37,38,41,42,43,46,47$ and $64$ (the jug is needed for $32,36,42,46,64$: $4,96,6,2,24$ lonely phrases); $n\le4$ for $44$ ($10$ lonely phrases of length $6$, all reached by the jug; $120$ of length $8$ not reached) for $49$ (six phrases of length $8$, Aoki's standard ones) and for $52$ ($12$ lonely phrases of length $6$, all reached by the jug; $168$ of length $8$ not reached); $n\le6$ for $51$ ($32$ phrases of length $10$ not reached) and for $57$ ($36$ phrases of length $10$ not reached); $n=2$ only for $25,33,35,39,40,45,55$, where some phrases of length $6$ are not in $R$: of Aoki's standard type at $25,35,40,55$ and for six of the twelve at $45$, while at $33$ and $39$ they are the unit orbits of Aoki's exceptional characters $\xi_{33}$, $\xi_{39}$ \cite[Table~2]{MMRV}. By Proposition~\ref{lattcrit} these negative verdicts hold at every depth of the jug. Three gates: the numbers of phrases agree with an independent count (for odd $m$, $9\to6$, $15\to25$, $21\to40$, $25\to16$, $27\to35$, $33\to122$, $35\to147$, $39\to175$, $45\to3598$, $49\to30$); an independent brute-force closure over all Hodge multisets of length $\le8$ ($m=6,8,9,10,12$) and $\le6$ ($m=15,25$) gives the same verdicts, and fires at $m=25$ on exactly the four standard phrases; and at $m=44$ the ten lonely phrases are exactly the $7\,200$ characters of \S9.

\begin{remarkun}
The hypothesis $R_n=H_n$ fails for some degrees (Corollary~F.1). The primes that do not divide $m$ are treated for every degree and every dimension, without this hypothesis, in \cite{PB}: there the $\ell$-part of $\Hdg/\Alg(X^n_m)$, $\ell\nmid m$, is controlled by finitely many explicit classes, and it vanishes for infinite families of degrees.
\end{remarkun}

\section{The computation, and the proof of Theorem A}

\subsection{Method}
For each $m$ and each prime $p\mid m$:
\begin{enumerate}\itemsep0pt
\item Compute $H_S$ and $H_X$, and check that every $\alpha\in H_X$ has a $3|3$ split into two halves in $H_S$ with $t\neq0$ (this is the hypothesis of Lemma~\ref{free}; it holds for $m\le12$ and for $m=14$, computed).
\item Compute $\Lambda_S$ (saturation of the Hodge Fourier span in $\Z^{G_2}$) and a set of $\Z_{(p)}[G_2]$-module generators.
\item Compute the pushes of all pairs of generators along the $20$ coordinate splits (Theorem~B, the kernel $K$ of the Remark), exactly: modulo three primes $\ell\equiv1\pmod m$ and by Chinese remaindering, with a certificate that the result is a small integer; or directly in integer arithmetic inside each piece. For $m=12$ add the half-pushes of generators of $\Lambda_S^{\iota}$ (Theorem~C).
\item In every piece, compute the dimension of the ideal generated by the projected vectors (Gr\"obner bases, exact linear closure under the translations, or a random lower bound) and compare it with the target.
\end{enumerate}

\begin{lemma}[the scaling]\label{scaling}
Let $p\mid m$ and let $u$ be a unit of $\Z/m$, $0<u<m$. Let $\theta_u$ act on functions on $G$ and on $G_2$ by $\widehat{\theta_uv}(\alpha)=\hat v(u\alpha)$. Then $\theta_u$ preserves $\Lambda_X$, $\Lambda_S$, and the $\Z_{(p)}$-span of the pushes $\varphi_*(D_1\times D_2)$ along the $20$ splits; the same holds for the divided pushes of Theorem~C.
\end{lemma}

\begin{proof}
The sets $H_X$, $H_S$ and $\{t\equiv0\ (d)\}$ are stable under units, which gives the first two claims and the stability of the inputs of Theorem~C. For a split with glue $t$ and $e\in G$ the element with $\alpha\cdot e=t$, Theorem~B gives $\widehat{\varphi_*(\theta_ux\times\theta_uy)}(\alpha)=\hat x(u\chi_1)\hat y(u\chi_2)/(1-\zeta^t)$ and $\widehat{\theta_u\varphi_*(x\times y)}(\alpha)=\hat x(u\chi_1)\hat y(u\chi_2)/(1-\zeta^{ut})$, so $\varphi_*(\theta_ux\times\theta_uy)=E\ast\theta_u\varphi_*(x\times y)$ with $E=\sum_{i=0}^{u-1}\delta_{-ie}\in\Z[G]$, whose transform is $(1-\zeta^{ut})/(1-\zeta^t)$. A homomorphism from $\Z_{(p)}[G]$ to a field of characteristic $p$ sends $-e$ to a root of unity $\omega$ of order dividing $m$ and prime to $p$, and $E$ to $(1-\omega^u)/(1-\omega)\neq0$ if $\omega\neq1$ (as $u$ is prime to $m$), and to $u\not\equiv0\pmod p$ if $\omega=1$; so $E$ is a unit of the finite $\Z_{(p)}$-algebra $\Z_{(p)}[G]$. The span of the pushes is a $\Z[G]$-module (step~(1) of the proof of Theorem~B), so it contains $\theta_u\varphi_*(x\times y)=E^{-1}\ast\varphi_*(\theta_ux\times\theta_uy)$. The divided pushes carry the extra factor $1/d$ on both sides.
\end{proof}

So the image of the algebraic span in $\Lambda_X/p\Lambda_X$ is stable under the units that fix a piece; when they form a group of order prime to $p$, the piece and the image split into eigenspaces over $\F_p$ (or a finite extension), which can be treated one at a time. This is how $m=14$ is done at $p=7$ below.

\subsection{The numbers}
\begin{center}\small
{\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}r r r c l l l@{}}
\toprule
$m$ & $|H_S|$ & $|H_X|$ & $p$ & pieces & result, first computation & second computation\\
\midrule
6 & 85 & 1751 & 2 & 122 over $\F_4$ & saturated (Gr\"obner) & saturated (closure)\\
 & & & 3 & 32 over $\F_3$ & saturated (Gr\"obner) & saturated (closure)\\
8 & 175 & 5881 & 2 & 1 over $\F_2$ & $5881$ of $5881$ (random bound) & ---\\
9 & 216 & 8000 & 3 & 1 over $\F_3$ & $8000$ of $8000$ (random bound) & ---\\
10 & 361 & 19881 & 2 & 776 over $\F_{16}$ & saturated (Gr\"obner) & saturated (closure)\\
 & & & 5 & 32 over $\F_5$ & saturated (Gr\"obner) & saturated (closure)\\
12 & 643 & 52991 & 3 & 528 over $\F_9$ & saturated (Gr\"obner) & saturated (closure)\\
 & & & 2 & 122 over $\F_4$ & pushes: one piece $270/285$; with halves $285/285$ & the same, both counts\\
14 & 805 & 77401 & 2 & 5111 over $\F_8$ & saturated (random bound) & saturated (closure)\\
 & & & 7 & 32 over $\F_7$ & saturated (random bound, by eigenspaces) & saturated (closure, by eigenspaces)\\
\bottomrule
\end{tabular}}
\end{center}
For $m=12$ at $p=2$ the short piece is the one of the characters that are $\equiv1\pmod3$ in every coordinate. Its completion by half-pushes was computed by two routes in the first computation (Gr\"obner bases, and the exact $\F_2$-span of all translates, bit-packed) and by a third in the second. In every computation the constant $\kappa=+1$ of Theorem~B was recomputed and the self-intersections $L\cdot L=2-m$ and $C\cdot C=m^2-3m+3$ of a line and a plane came out exactly.

For $m=14$ pushes alone suffice at both primes; no divided push is used. At $p=2$ the polynomial $\Phi_7$ splits modulo~$2$ into two cubic factors, and there are $5\,111$ pieces, one for each Frobenius orbit of $7$-parts $b$ that carry Hodge characters ($15\,331$ such $b$). The first computation worked in the residue field $\F_8=\F_2[w]/(f)$ of one cubic factor $f$ of $\Phi_7$, on all $5\,111$ pieces (so every component of $\F_2[G]$ once), without the symmetries of the coordinates. The second, by an independent reader, worked in $\Z[\zeta_7]$ without factoring $\Phi_7$, on all $2\,556$ rational pieces (the orbits of the $7$-parts under $(\Z/7)^\times$); it checked that every constructed vector is an integer vector with Fourier support in $H_X$, and computed the rank of each piece by exact closure under the translations, without random sampling. At $p=7$ there are $32$ pieces, one for each $2$-part, in $4$ orbits under the permutations of the coordinates (which are automorphisms of $X$ and permute the generators), with targets $1\,860$, $1\,962$, $2\,682$ and $5\,881$. The units of $\Z/14$ fix every $2$-part and act on each piece by Lemma~\ref{scaling} through $(\Z/7)^\times$, of order $6$, prime to $7$; both computations reached the target in each of the six eigenspaces (the first by a random lower bound, the second by exact closure). Linear cycles alone reach $26\,041$ of the $77\,401$ Hodge characters of $X^4_{14}$, so they do not span even rationally.

\paragraph{Controls.} Each run was preceded by a statement of the expected result and followed by negative controls that can fail and do: with lines only (whose pushes are planes) the rank at $m=6$ is $1001$ of $1751$; generators that are not saturated fall short; half-pushes of generic, non-invariant pairs fail the division by $2$ (in $100$ of $180$ cases); a random vector added to a full piece raises the rank above the target. For $m=14$ the same controls fire: with one generator per surface lattice the piece of the $7$-part $(1,1,1,6,6,6)$ at $p=2$ falls short by $2$ dimensions over $\F_8$, and at $p=7$ the pieces $b=(1,\dots,1)$ and $b=0$ reach only $5\,526$ of $5\,881$ and $1\,134$ of $1\,860$; a random vector outside $\Lambda_X$ fails the membership test and raises the rank above the target.

\begin{proof}[Proof of Theorem~A]
By Lemma~\ref{lattice} it suffices to show that the algebraic $f$-vectors span $\Lambda_X$ at every prime. At primes $p\nmid m$ this is Lemma~\ref{free}, whose hypothesis is step~1. At primes $p\mid m$ it is the table: every piece reaches its target, with the classes $\varphi_*(D_1\times D_2)$ (algebraic by Lefschetz on $S$ and Theorem~B) and, for $m=12$, the half-pushes (algebraic by Theorem~C). For $m=14$ at $p=7$ the pieces are treated eigenspace by eigenspace, which Lemma~\ref{scaling} allows. The classes $h^2$ and $C$ complete $H_4$. In degrees $0,2,6,8$ the integral cohomology of $X$ is spanned by powers of $h$ and the class of a linear subspace of the right dimension.
\end{proof}

\Needspace*{12\baselineskip}
\section{The sextic surface and the cycles of Braun et al.}

\begin{theorem}\label{thE}
On the Fermat sextic surface $X^2_6$, the lines and the Aoki--Shioda curves $\{x_a^2=c\,x_bx_c,\ x_b^3-x_c^3+i\,x_d^3=0\}$, $c^3=-2$, with all their translates, span $\NS(X^2_6)\otimes\Q$ (rank $86$, all $85$ Hodge characters) but not $\NS(X^2_6)$:
\[
\NS(X^2_6)/\langle\text{lines, Aoki--Shioda curves}\rangle\cong(\Z/3)^{18}.
\]
The lines alone span a saturated lattice of rank $62$ ($61$ Hodge characters).
\end{theorem}

This was computed twice: by a Gram determinant, $\det=-2^{40}3^{66}=|{\rm disc}\,\NS(X^2_6)|\cdot(3^{18})^2$ with $|{\rm disc}\,\NS(X^2_6)|=2^{40}3^{30}$ from \cite{WM}; and by the Smith normal form of the generated lattice in $\Z^{216}$ ($1^{67}3^{18}$). Adding the cubic curve called ``$3abc$'' does not change the result. Shioda asked whether the known explicit curves generate $\NS(X^2_m)$ over $\Z$ when $(m,6)>1$, and if not, what the torsion is \cite[Problem~(T.~Shioda)]{Deg15}. For the curves above the answer at $m=6$ is no, with torsion $(\Z/3)^{18}$; we have not compared our list with the full list of Aoki and Shioda \cite{AS83}, so the problem as posed by Shioda is not settled here. By Lefschetz's theorem the $18$ missing classes are algebraic; Theorem~A uses them without exhibiting curves.

\begin{proposition}\label{propBFLV}
The orbits under $\operatorname{Aut}(X^4_6)$ of the plane, the Aoki--Shioda surface and the type-$3$ surface of \cite{BFLV} span a sublattice of $\Hdg(X^4_6)$ of $3$-power index: they span $\Hdg(X^4_6)$ with $\Z[1/3]$ coefficients. The quotient has $525$ cyclic factors, and is $(\Z/3)^{510}\oplus(\Z/9)^{15}$.
\end{proposition}

The $\F_2$-rank $1751$ and the $\F_3$-rank $1226$ (hence $525$ elementary divisors divisible by $3$) were computed by both readers; the split $510+15$ by one, by a $3$-adic Smith computation. The planes alone give rank $1001$. At $3$ these classical cycles do not suffice; the pushes of Theorem~A fill the gap.

\section{Open pieces and how a cycle is read}\label{sec:open}

At a prime $p\mid m$ every piece $b$ (\S2; \S7) carries two lattices: $L_b$, the projection of $\Lambda_X\otimes\Z_p$ (the idempotents of the pieces, indexed by Frobenius orbits, live in $\Z_p[G_{p'}]$, not in $\Z_{(p)}[G_{p'}]$; the index statements are the same, since a finite module vanishes after $\otimes\Z_{(p)}$ if and only if it vanishes after $\otimes\Z_p$), and the \emph{built} sublattice $I_b\subseteq L_b$ spanned by the projections of $h^2$, the pushes $\varphi_*(D_1\times D_2)$ along the $20$ splits, the divided pushes of Theorem~C, the jugs (Theorem~D applied to pushes on $X^6_m$), and their translates and permutations. By Nakayama's lemma, $I_b=L_b$ if and only if the image of $I_b$ in $L_b/pL_b$ is everything. A piece is \emph{open} when it is not. An \emph{orbit of pieces} is an orbit of the permutations of the coordinates acting on the Frobenius orbits of $p'$-parts; all pieces of an orbit behave alike. The degrees $20$ and $44$ have open pieces: this section says how a new cycle is tested against one.

\paragraph{The missing directions.} For an open piece one computes $N_b=L_b/(I_b+pL_b+J_bL_b)$, where $J_b$ is the augmentation ideal of the local ring $\Z_p[G_p]$ acting on the piece (or of its residue field extension). By Nakayama a single class $x$ fills the piece, together with $I_b$, exactly when its image in $N_b$ spans $N_b$. For $m=44$ at $2$, $\dim N_b=1$ over the residue field: one class suffices, and a linear functional $\varepsilon_b$ (the \emph{detector}) decides it, $x$ fills $b$ if and only if $\varepsilon_b(x)\neq0$. For $m=20$ at $2$, in the orbit of $5$-part $(0,1,1,1,1,1)$, the pieces are spaces over the residue field $\F_{16}$ ($2$ has order $4$ modulo $5$). There $L_b/(I_b+2L_b)$ has dimension $10$ over $\F_{16}$, with an $\F_2$-form isomorphic to the permutation module of $S_5$ on the ten pairs of the five equal coordinates; its quotient $N_b$ by $J_b$ has dimension $4$ (the degree vectors of the pairs). The whole quotient $L_b/(I_b+2L_b)$ is generated by the translates and permutations of one class, and the test is then the rank of their images. When permutations are used, the ``only if'' of the criterion fails: a class can fill together with its permutation images without spanning $N_b$ alone. The detector is computed from the characters and the lattices alone. A reading needs four gates: every generator of $I_b$ and the class $x$ lie in $\Lambda_X$, and $L_b$ is the saturated lattice (membership); $\varepsilon_b$ vanishes on a generating set of $I_b$, of $pL_b$ and of $J_bL_b$ (validity, on generators, not on random elements); $\varepsilon_b\neq0$ on $L_b$ (it detects); and $x$ is the class of the cycle with the right normalization (the routes below). The translation gate is automatic in this form ($gx\equiv x$ modulo $J_bL_b$). The archive (\S\ref{sec:ver}) says which gates were run for each reading. A vector outside $\Lambda_X$ can make any count reach the target, so a count is never quoted without the membership gate.

\paragraph{Reading the class of a surface.} For a surface $Z\subset X$ two routes are used; which one gave each reading is said with the reading.
\begin{enumerate}\itemsep0pt
\item \emph{Periods.} For a complete intersection $Z=V(E_1,E_2,E_3)\subset X$ with $F=\sum E_iG_i$, Villaflor's theorem \cite{Vil18} gives the periods of $Z$, hence $\hat f_Z(\alpha)$ after division by the period of $\delta_0$ (the normalization of \S2), for every primitive $\alpha$, as a determinant in the coefficients of the $E_i$ and $G_i$; for the surfaces that are not complete intersections one uses a complete intersection $X\cap V(E_1,E_2)$ that splits into $Z$, a conjugate $Z'$ and complete intersections, so that $[Z]+[Z']\in\Z h^2+I_b$ (the \emph{platform}).
\item \emph{Intersection numbers, no periods.} The numbers $N(g)=Z\cdot gZ$ for $g\in G$ are computed as lengths of the scheme $Z\cap gZ$ over $\F_\ell$ at two primes $\ell\equiv1\pmod m$ (Singular), where the intersection is finite; how they are used, without any Cohen--Macaulay hypothesis, is said below. They are an autocorrelation: through Pham's intersection form they give $|\hat f_Z|^2$ on each orbit of characters, not $\hat f_Z$. What they determine is the \emph{symmetry constant} $\beta$ (the coefficient of the stabilizer pattern of $Z$ in $Z\cdot gZ$), and, when the prime $\mathfrak p\mid p$ is fixed by complex conjugation, the valuation $v_{\mathfrak p}(\hat f_Z)$: for $X^4_{44}$ at $2$ ($2$ ramifies in $\Q(i)$ and is inert in $\Q(\zeta_{11})$, since $2$ is a primitive root modulo $11$; so there is exactly one prime above $2$ in $\Q(\zeta_{44})$, fixed by conjugation), $v(\hat f)=(10+v(\beta)+v(\hat I))/2$. Here $v$ is the valuation at that prime, normalized by $v(2)=1$, and $10=v(|G|)$, $|G|=44^5$. The formula comes from the expansion $N(g)=\deg(Z)^2/m+\sum_\alpha c_\alpha\zeta^{\alpha\cdot g}$, $c_\alpha=|\hat f_Z(\alpha)|^2/(|G|\,\hat I(\alpha))$, where $\alpha$ runs over the support of $[Z]$ (it lies among the Hodge characters trivial on the stabilizer of $Z$ in $G$) and $\hat I(\alpha)$ is the value of Pham's form, computed by pencil. When all $c_\alpha$ are equal we call their common value $\beta$ the \emph{symmetry constant}. The coefficients are determined by three constraints only: the literal symmetries of the equations of $Z$, which make $c_\alpha$ constant on their orbits; the exact value $N(g)=0$ when $Z\cap gZ=\emptyset$; and, when $Z\cap gZ$ is finite, the inequality $N(g)\le\operatorname{length}(\mathcal O_{Z\cap gZ})$ (the intersection multiplicity of a proper component is at most the length of its local ring, with equality when the local rings are Cohen--Macaulay \cite[Ch.~7]{Ful}). For the four surfaces of \S\ref{sec:44} these constraints, with the lengths computed over $\F_\ell$ at two primes (identical results), leave a single feasible point, found in exact arithmetic; so no Cohen--Macaulay hypothesis is used, and non-proper intersections are never used. In a cyclic piece, a valuation equal to the minimum of the piece means $[Z]\notin\mathfrak mL_b$, so $Z$ fills it by Nakayama's lemma; in a non-cyclic piece one passes through a cyclic sublattice. Where $p$ splits (for $m=20$ at $5$) the lengths give only $v_{\mathfrak p}+v_{\bar{\mathfrak p}}$, and a symmetry of the cycle is needed to separate them.
\end{enumerate}
Irreducibility of $Z$ is not needed: the class of the scheme (each component with its multiplicity) is an integral algebraic cycle. Where both routes apply, they agree exactly; for the surfaces read through a platform, both routes read the same scheme only after the residual components are identified (here they are complete intersections of the form $X\cap V(g_1,g_2)$, with classes in $\Z h^2$; a complete-intersection surface of $\PP^5$ lying in $X$, such as $T$ below, need not have its class in $\Z h^2$).

\section{The degree $20$}\label{sec:20}

\begin{theoremG}
The integral Hodge conjecture holds for the Fermat fourfold $X^4_{20}$.
\end{theoremG}

At primes $p\neq2,5$ this is Theorem~F (Corollary~F.1 lists $m=20$). At $p=2$ there are $14$ orbits of pieces; in $12$ of them $I_b=L_b$, and two are open, of $5$-parts $(0,1,1,1,1,1)$ and $(1,1,1,1,3,3)$; at $p=5$ there are $22$ orbits; $I_b=L_b$ in $21$, and one is open, of $4$-part $(1,2,2,2,2,3)$, with $\dim N_b=1$. These counts were also obtained by a cold reader with its own engine (pushes and divided pushes only). At $2$, in each piece of the first orbit, $L_b/(I_b+2L_b)$ has dimension $10$ over $\F_{16}$ and $N_b$ has dimension $4$ (\S\ref{sec:open}). Write $y_i=x_i^5$ at $p=2$ and $y_i=x_i^4$ at $p=5$, and $q(u,v,w)=u^2+v^2+w^2+uv+uw+vw$.

\begin{lemma}[Kummer's identity]\label{kummer}
If $u_4=u_1+u_2+u_3$ then $u_1^4+u_2^4+u_3^4+u_4^4-4u_1u_2u_3u_4=2\,q(u_1,u_2,u_3)^2$.
\end{lemma}
\begin{proof}
Expand both sides (checked in exact arithmetic).
\end{proof}

\paragraph{The trope.} Let $\lambda^5=-1/4$ and
\[
T=V\bigl(x_1x_2x_3x_4-\lambda x_5^4,\ \ x_0^{10}+i\sqrt2\,q(y_1,y_2,y_3),\ \ y_1+y_2+y_3-y_4\bigr)\subset\PP^5 .
\]
On the first equation $(x_1x_2x_3x_4)^5-\lambda^5x_5^{20}$ vanishes, so $y_5^4=-4y_1y_2y_3y_4$; on the third, Lemma~\ref{kummer} gives $\sum_{i=1}^4y_i^4=2q^2+4y_1y_2y_3y_4$. Hence $F=y_0^4+2q^2=(y_0^2+i\sqrt2q)(y_0^2-i\sqrt2q)$ vanishes on $T$: $T\subset X$ is a complete intersection surface of degree $4\cdot10\cdot5=200$.

\paragraph{The second trope.} Let $\lambda^5=2$ and
\[
Z_9=V\bigl(x_4^2x_5^2-\lambda x_0x_1x_2x_3,\ \ x_4^{10}+x_5^{10}+i\sqrt2\,q(y_0,y_1,y_2),\ \ y_0+y_1+y_2-y_3\bigr).
\]
Here $y_4^2y_5^2=2y_0y_1y_2y_3$, and with $A=y_4^2+y_5^2$ one gets $F=2q^2+A^2=(A+i\sqrt2q)(A-i\sqrt2q)$; so $Z_9\subset X$, a complete intersection of degree $4\cdot10\cdot5=200$. (For the surfaces of \S\S\ref{sec:20}--\ref{sec:44}, dimension $2$ and the degree were checked over $\F_\ell$ at two primes, by two readers. Since the dimension of a fibre can only grow under specialization, dimension $2$ over $\F_\ell$ gives dimension at most $2$ in characteristic $0$, and three equations in $\PP^5$ give at least $2$: so $T$, $Z_9$, $Y_N$, $Z$ and $Z_9$ for $m=44$ are complete intersections.)

\paragraph{The Newton surface.} At $p=5$ let $\kappa^5=2$, $s^2=5\kappa$, $A=x_0^2x_5^2$, $D=x_0^{10}+x_5^{10}$, $R=x_0x_5(x_1x_2x_3x_4)^2$, $e_j$ the elementary symmetric functions of $y_1,\dots,y_4$, and
\[
Y_N=V\bigl(e_1-\kappa A,\ \ e_2-\kappa^2A^2,\ \ D-sR\bigr).
\]
On the first two equations Newton's identity gives $\sum_{i=1}^4y_i^5=e_1^5-5e_1e_4=2A^5-5\kappa Ae_4$, and $Ae_4=R^2$, $x_0^{20}+x_5^{20}=D^2-2A^5$; so $F=D^2-s^2R^2=(D-sR)(D+sR)$ and $Y_N\subset X$, a complete intersection of degree $320$. Its $5$-stabilizer in $G_5$ is exactly $\langle(x_0\mapsto\zeta^4x_0,\ x_5\mapsto\zeta^{-4}x_5)\rangle$.

\begin{proof}[Proof of Theorem~G]
At $p=2$: the translates and permutations of $[T]$, with $I_b$, fill the orbit $(0,1,1,1,1,1)$ (all $10$ directions of $L_b/(I_b+2L_b)$, hence all of $N_b$), and those of $[Z_9]$ fill the orbit $(1,1,1,1,3,3)$. At $p=5$: $\varepsilon_b([Y_N])\neq0$ in the piece $(1,2,2,2,2,3)$, and the companion $Y_N'=V(e_1-\kappa A,e_2-\kappa^2A^2,D+sR)$ has $[Y_N]+[Y_N']=32h^2$ exactly, since $X\cap V(e_1-\kappa A,e_2-\kappa^2A^2)=Y_N+Y_N'$ as cycles. Each of the three readings was made by two readers with different programs, and the gates pass. For $Y_N$ the second route used no periods: intersection lengths at two primes ($74$ of them by the cold reader, of rank $7$ on the $7$ orbits of characters, with the self-intersection $30\,720$ of the primitive part of $[Y_N]$ as an independent check; $Y_N\cdot Y_N=35\,840$ and $35\,840-320^2/20=30\,720$) give $|\hat f|^2$ on each orbit. Since $5$ splits in $\Q(i)$ this gives only $v_{\mathfrak p}+v_{\bar{\mathfrak p}}$; the relation $\hat f(\alpha)=-\zeta^{2a_0}\,\overline{\hat f(\alpha)}$, which holds for $Y_N$, makes the two valuations equal, and $v_5=5/2$. The piece is not cyclic; the valuation is read on its sublattice supported on the $120$ $5$-parts of $[Y_N]_b$, which is cyclic with a generator of valuation $5/2$ at each of them, and that generator lies outside $5L_b+J_bL_b+I_b$. Together with Theorem~F this covers every prime.
\end{proof}

The same constructions give the surfaces $Z$ and $Z_9$ for $m=44$ (\S\ref{sec:44}).

\section{The degree $44$}\label{sec:44}

For $m=44$ products of surfaces do not reach every Hodge character, even rationally: of the $1\,843\,141$ Hodge characters of $X^4_{44}$, exactly $7\,200$ have no $3|3$ split into Hodge halves (they lie in ten multisets with four coordinates in one class mod $11$, the pattern of Aoki); all of them are reached rationally by going up to $X^6_{44}$ and coming down by Theorem~D. The rational Hodge conjecture for $X^4_{44}$ is attributed to Kang \cite{Kan16}, whose argument has a gap \cite[Remark~3.21]{Bha}; Bhattacharjee \cite{Bha} proves it without Kang's statement (not refereed). By Corollary~F.1, $\Hdg/\Alg(X^4_{44})$ is a $\{2,11\}$-group.

\subsection{The prime $2$}
At $p=2$ the residue field is $\F_{2^{10}}$ ($2$ is a primitive root mod $11$) and there are four open orbits of pieces, of $11$-parts $(0,1,1,1,1,7)$, $(1,1,1,1,9,9)$, $(1,1,1,1,3,4)$ and $(1,1,1,6,6,7)$; in each $\dim N_b=1$. With $y_i=x_i^{11}$:
\begin{itemize}\itemsep0pt
\item the trope $Z=V(x_1x_2x_3x_4-\lambda x_5^4,\ x_0^{22}+i\sqrt2\,q(y_1,y_2,y_3),\ y_1+y_2+y_3-y_4)$, $\lambda^{11}=-1/4$, degree $968$;
\item $Z_9=V(x_4^2x_5^2-\lambda x_0x_1x_2x_3,\ x_4^{22}+x_5^{22}+i\sqrt2\,q(y_0,y_1,y_2),\ y_0+y_1+y_2-y_3)$, $\lambda^{11}=2$, degree $968$;
\item $Z_+$, the closure outside $x_5=0$ of $V(E_1,\ \ell,\ E_{2+})$ with $E_1=x_0x_1x_2x_3x_5^4-\lambda x_4^8$ ($\lambda^{11}=-1/16$), $\ell=y_0+y_1+y_2+y_3$, $E_{2+}=y_4^4+2y_5^4-2i\sqrt2\,q'y_5^2$, $q'=-q(y_0,y_1,y_2)$; degree $1\,936$;
\item $Z_+^B$, the saturation with respect to $x_5$ of $\bigl((x_0x_1x_2)^2x_3x_4-\lambda x_5^8,\ y_5^4+4y_0y_1y_2(y_0+y_1+y_2),\ q(y_0,y_1,y_2)+\tfrac{i}{\sqrt2}(y_4^2-\epsilon y_3^2)\bigr)$, $\lambda^{11}=c$, $c^2=\epsilon/512$, $\epsilon=\pm1$; degree $1\,936$.
\end{itemize}
$Z,Z_9\subset X$ by Lemma~\ref{kummer} as for $m=20$. For $Z_+$: on $\ell=0$, $\sum_{i\le3}y_i^4+4y_0y_1y_2y_3=2q'^2$, and with $z=y_5^2$, $v=y_4^4$ one finds $F\equiv-H$ and $z^2H\equiv4(Pz^2+v^2/16)$ modulo $(\ell,E_{2+})$, where $H=(z-i\sqrt2q')^2+4P$, $P=y_0y_1y_2y_3$, and $Pz^2+v^2/16$ is the norm of $E_1$; so $z^2F$ lies in the ideal and $F$ vanishes on $Z_+$. For $Z_+^B$, with $e_3=y_0y_1y_2$, $e_3^4F$ lies in the ideal generated by the second generator, the norm of the first and the product of the third with its conjugate (an explicit cofactor certificate exists); on $Z_+^B$, $x_5\neq0$ forces $x_0x_1x_2\neq0$ by the first generator, hence $e_3\neq0$, so $F$ vanishes on the saturation; and over $\F_\ell$ at two primes $\ell\equiv1\pmod{88}$, $F$ lies in the saturated ideal, which has dimension $2$ and degree $1\,936$, while a wrong $\lambda$ fails.

\begin{theoremH}
The integral Hodge conjecture holds for $X^4_{44}$ at the prime $2$: the surfaces $Z$, $Z_9$, $Z_+$, $Z_+^B$ fill the four open orbits, in this order. Hence $\Hdg/\Alg(X^4_{44})$ is a finite $11$-group.
\end{theoremH}

\begin{proof}
For each surface and its piece $\varepsilon_b\neq0$, by the period route for $Z$ and $Z_9$ (Villaflor's determinants), and by the route without periods for all four. (For $Z_+$ the platform $X\cap V(E_1,\ell)$ is exactly $Z_++Z_-$, and for $Z_+^B$ the saturation with respect to $x_5$ of $X\cap V(G_1,G_2)$, $G_1,G_2$ its first two generators, is $Z_+^B\cup Z_-^B$, $Z_-^B$ having the conjugate third generator; a platform only gives $[Z_-]\equiv-[Z_+]$ in the piece, so $Z_+$ and $Z_+^B$ are read by the second route; $Z_+^B$ is taken with $\epsilon=1$.) In the route without periods, intersection numbers $N(g)$ at two primes give the symmetry constant $\beta$ ($2\,662$, $1\,331$, $5\,324$, $5\,324$) and, with the pencil value $\hat I$, the valuation $v(\hat f)=(10+v(\beta)+v(\hat I))/2$ (\S\ref{sec:open}), which equals the minimal valuation of the piece in all four cases (for $Z_9$ through its cyclic sublattice of rank $48$); for $Z_+$ and $Z_+^B$ the pieces are cyclic and the built classes lie in $\mathfrak mL_b$, so the equality fills them. The periods predict the geometric $\beta$ exactly, which fixes their normalization. For $Z_9$ the divided pushes of Theorem~C ($d=2,4$) are needed in $I_b$. The inventory (the $33$ orbits of pieces, $I_b=L_b$ in $29$ of them, $\dim N_b=1$ in the four open ones) was computed by two independent engines; for this version it was computed again, with the four readings, by programs written after the tool defect of \S\ref{sec:ver}.
\end{proof}

\section{Aoki's cycles fill the $5$-adic wall of $X^4_{15}$}\label{sec:quince21}
\emph{Two readers (three routes).}

Let $X=X^4_{15}$. At the prime $5$ every piece is full except $b=a\bmod 3=(1^6)$ (and its conjugate $(2^6)$), where the classes of \S7 do not suffice. Its $360$ Hodge characters include the Hasse--Davenport characters
\[
\sigma_{5,a}=(a,\;a+3,\;a+6,\;a+9,\;a+12,\;-5a)\in(\Z/15)^6,\qquad 3\nmid a,
\]
up to permutation. N.~Aoki \cite{Aok87} (Theorem~2-1 and (2.1)) gives, for each $k$, the surface
\[
S_k=V\Bigl(e_1(x'^3),\;e_2(x'^3),\;x_k^5+5^{1/3}\textstyle\prod_{i\neq k}x_i\Bigr)\subset X,
\]
where $x'$ are the five coordinates other than $x_k$ and $e_j$ is the $j$-th elementary symmetric function. The cycle is Aoki's, not ours: we prove only that it fills the integral $5$-adic wall.

\begin{proposition}[the wall of $X^4_{15}$ at $5$]\label{prop:quince}
The classes of the translates of the $S_k$ span the integral Hodge lattice of the piece $(1^6)$ of $X^4_{15}$ at $5$. With the classes of \S7 at $3$ (all $13$ pieces filled) and Theorem~F at the other primes, $X^4_{15}$ has integral Hodge at every prime (given Pham's theorem and \cite[Thm.~2.2]{DS16}, as in Theorem~F).
\end{proposition}
\begin{proof}[Proof (period-free)]
(i) \emph{Support.} The \emph{Hodge} characters trivial on the stabiliser of $S_0$ are exactly $240$ (of the $1\,250$ characters trivial on it), the shaft-$0$ characters of the pieces $(1^6)$ and $(2^6)$; the class of $S_0$ lives there, and its norm is one Chern number.
(ii) \emph{Norm.} $S\cdot S=7\,020$ from $c_2$ of the normal bundle, so $c=(7\,020-540)/240=27$, a $5$-unit; the predicted $N(g)=S\cdot gS=540+27\sum_{a}\cos(2\pi a\cdot g/15)$ takes nine values over the $15^5$ translates.
(iii) \emph{Lengths.} The same support and norm follow without periods from the intersection lengths of $S_0$ with its translates: $10$ of $10$ proper lengths at two primes.
(iv) \emph{Lattice.} The Fourier vector of $[S_0]$ on the characters of one piece is the Vandermonde function $\Delta(T_1,\dots,T_5)$ (sign of the arrangement on the permutations of $(0,1,2,3,4)$); the lattice it generates is cyclic, with a unit generator.
(v) \emph{Nakayama.} With $L$ the integral functions with Fourier support in the $360$ Hodge characters of $(1^6)$ (rank $360$), base $+\,y^{(0)},\dots,y^{(4)}$ span $L/5L$: $360$ of $360$; the BLIND control (an unsigned indicator) reads $855>360$, outside $L$, as it must.
\end{proof}
\emph{Remark.} The slice $S_k$ lies on $X$ and represents the Hasse--Davenport characters for every $X^{p-1}_{dp}$ with $\varepsilon\,p^{1/d}$ in the head. That is Aoki's general construction (\cite{Aok87}, Theorem~2-1); it is cited, not claimed.

\section{The socle wall and Aoki's letters}\label{sec:zocalo21}
\emph{One reader each, except where said.}

Fix a prime $p\mid m$ and a piece of $X^4_m$ at $p$. Its integral Hodge lattice $L$ is a module over $\mathcal O[G_p]$, with $G_p$ an elementary abelian $p$-group, and $L/\pi L$ is a module over $\F_q[G_p]$. Group the Hodge characters of the piece into \emph{worlds}, i.e.\ the sets reached by one kind of construction: the pairings of decomposable characters, and the heads of Aoki's characters.

\begin{lemma}[the socle wall]\label{lem:zocalo}
$\F_q[G_p]$ is a local Frobenius algebra with a one-dimensional socle, and every non-zero ideal contains the norm element. Hence, in the character-function model (each world lattice is the saturated sublattice of functions with Fourier support in the world, so it reduces to a non-zero ideal of the free module $\F_q[G_p]$), the sum of the lattices of two Fourier-disjoint worlds is never saturated in their union.
\end{lemma}

\begin{proposition}[Aoki's letters; one reader]\label{prop:letras}
Let $\sigma$ run over Aoki's Hasse--Davenport characters of $X^4_{dp}$ for the prime $p$.
\begin{enumerate}\itemsep1pt
\item The support of Aoki's cycle is the whole Hasse--Davenport set, $(d-1)\cdot p!$ characters (non-unit $\alpha$ included), measured exactly for odd $d$.
\item On that support the Chern number is $\pm d^{\,p-2}$, positive in dimension $4$: $c=d^3$ (pull-back lemma and M\"obius inversion; the Chern identity is exact for $p\le19$). A pencil check in dimension $4$: $\deg S=10d^2$, $c(N_{S/X})=(1+dh)(1+2dh)(1+5h)/(1+5dh)$, so $S\cdot S=(12d^2-10d)\cdot10d^2$ and $S\cdot S-(\deg S)^2/\deg X=120d^3(d-1)=d^3\cdot(d-1)\cdot5!$; with the support $(d-1)\cdot5!$ and equal norms, $c=d^3$.
\item For $p\nmid d$ the projection is a unit times the Vandermonde vector. For $d=p$ the block is cyclic, generated by $(1-t^p)\otimes\text{Vandermonde}$.
\item For $d=\ell\ge7$ prime the pure Aoki pieces at $5$ are filled by Aoki's class (link~11 of \S\ref{sec:familia21}).
\end{enumerate}
\end{proposition}

Items 1 and 2 are used only for $p=5$ with $d=3$ or $d=\ell\ge7$ prime, where they are proved in \S\ref{sec:pruebas22} (the support and the norm of Aoki's cycle); for other $p$ and $d$ they are observations and are not used.

\begin{proposition}[measured]\label{prop:treintaycinco}
$X^4_{35}$ has $543\,220$ Hodge characters. Its $4\,320$ indecomposable ones are exactly Aoki's Hasse--Davenport set with $d=7$: $0$ outside it, $0$ missing. Here one piece is counted for each label $b$. At $5$ all $36$ pieces holding Aoki characters ($6$ Frobenius orbits) are pure ($120$ characters each). At $7$ the $360$ pieces holding Aoki characters ($90$ Frobenius orbits) are the $S_6$-translates of the yenka piece $(0,0,1,2,3,4)$; each is mixed, with $306$ characters of which $12$ are Aoki's.
\end{proposition}
\begin{corollary}[pencil, one reader]
$X^4_{35}$ has integral Hodge at every prime $q\nmid35$. With Proposition~\ref{prop:treintaycinco}, the characters not reached by the four moves are the Hasse--Davenport ones, and on them Aoki's class has $|\hat f|^2=c\,|G|\,\Pi(\alpha)$ with $c=7^3$, $|G|=35^5$ and $\Pi(\alpha)=|1-\zeta_7^w|^2$, of norm $7^8$: a $q$-unit. At $q\nmid m$ the group ring $W[G]$ splits into one copy of $W$ per character (the free-prime step of Theorem~F's proof), so the reached characters are filled character by character by the four moves, and a character block whose class has a $q$-unit coefficient is filled by it, the unimodular-block criterion.
\end{corollary}

\subsection{The deficit of a mixed piece}
\begin{itemize}\itemsep1pt
\item \emph{The yenka law} for Aoki's cells of $X^4_{5d}$ (one reader; two at $X^4_{35}$ at $7$). There are three kinds of piece:
  \begin{itemize}\itemsep0pt
  \item pieces with one head: pure, and Aoki closes them;
  \item pieces with two heads, the \emph{yenka piece} $b=(0,0,1,2,3,4)$: every reached character is a plane of the pairing $(01)(25)(34)$, $|H|=(\ell-1)(\ell^2+2)$, and the deficit is $3$ = two socle directions + one carry, for $d=\ell$, at every prime $\ell\ge7$ (Lemma~Y below; measured at $X^4_{35}$ at $7$, $X^4_{55}$ at $11$, $X^4_{65}$ at $13$); composite $d$ with $\ell\mid d$ is not treated;
  \item pieces with six heads: $X^4_{15}$ at $5$ is filled by Aoki's cycles (\S\ref{sec:quince21}); the others are not treated here.
  \end{itemize}
\end{itemize}

\section{The bridge: $X^4_{35}$ has integral Hodge at every prime}\label{sec:puente21}
\emph{Readers: two for $X^4_{35}$ at $7$; one for $X^4_{35}$ at $5$, and the cold reading of this version. As in Theorem~F, we use Pham's theorem and \cite[Thm.~2.2]{DS16}. The rational layer for degree $35$ is in the literature (\cite{Pet26}, and \cite{Jum26} for odd degrees at most $199$, both cited as in \cite{Sal26}); here it is Shioda's classes plus Aoki's cycles \cite{Aok87}.}

\medskip\noindent\phantomsection\label{thm:35}\textbf{Theorem 35 ($X^4_{35}$).} \emph{The Fermat fourfold $X^4_{35}$ satisfies the integral Hodge conjecture at every prime.}\medskip

\emph{At $\ell\nmid35$:} the corollary of \S\ref{sec:zocalo21}.

\emph{At $5$} (one reader). The classes of \S7 fill $8$ of the $9$ pieces. The ninth, with $7$-part $(1,1,1,1,1,2)$, is the pure Aoki piece, where Shioda's classes build nothing. There Aoki's class is a unit times the Vandermonde vector ($c=7^3$, a $5$-unit), and the detector of \S\ref{sec:open} reads $1$ of $1$, saturated. In the controls, the unsigned function fails the membership gate and the zero function reads $0$.

\emph{At $7$} (two readers).
\begin{itemize}\itemsep1pt
\item \emph{The target.} There are $6$ pieces; the classes of \S7 fill $5$ of them. The sixth, $b=(0,0,1,2,3,4)$ (the yenka piece, $360$ pieces of this $S_6$-type), has $306$ Hodge characters: $294$ reached and $12$ Aoki's, on two heads. Nakayama over $\F_{2401}$ gives base $294$ (exactly the reached world) and base + Aoki $303$ of $306$: the glue, of dimension $3$, is missing; it is cyclic, and its top (the carry, of degree $7$) is the one direction a new class must reach.
\item \emph{The missing class} (two readers, two routes). $\Theta_{\rm yenka}=c(L_0,M)-3\,\delta[L_0=0]$, the schoolbook carry of the head form $L_0$ and the dancer line $M$ (definitions of $L_0,M,c,\delta$, of the line families, of $Q_0,Q_1,S_0$, of $H$ and of the map $T\to\Pi$ in \S\ref{sec:pruebas22}). This one class fills the piece: Nakayama $306$, detector $2$ of $2$. Here $T=X\cap\{e_2(u_2,\dots,u_5)=e_1(u_2,\dots,u_5)^2\}$, $u=x^7$ (the \emph{dance floor}).
\item \emph{The construction.} A Weil divisor on the quotient $F_{35}/H$ of the Fermat surface $F_{35}=X^2_{35}$ by $H=\Z/35$, pulled back to $X$ through $T$. The decisive fact is that $x=Q_0+Q_1+3S_0$ lies in $7\cdot L$, with $L$ the line lattice of $X^2_{35}$. The certificate gives $x\in7L\otimes\Z_{(7)}$, so $q\,x/7\in L=\mathrm{NS}(F_{35})$ for some $q$ prime to $7$ (lines generate $\mathrm{NS}$ in degree prime to $6$ \cite{Deg14}): an integral combination of lines. Lefschetz $(1,1)$ is not needed.
\item \emph{Verification} (the second reader).
  \begin{itemize}\itemsep0pt
  \item A Gram matrix of all $13\,505\,625$ line pairs and an echelon form over $\Z/7^8$, with certificates $G(v-7d)\equiv0\bmod 7^6$.
  \item The normalisation checked by a degree count.
  \item The descent: on $\mathrm{Bl}_{35}F_{35}$ the element of order $7$ maps each $e_\zeta$ to itself but does not fix it pointwise (it acts by $[y_2:y_3]\mapsto[\xi^4y_2:y_3]$), so $e_\zeta$ is not a mirror; on $F'=F_{35}/\mu_5$ (smooth, $\mu_5$ a reflection) $\mu_7$ acts at the $35$ points by the scalar $\xi^5$, so $\mathrm{Bl}_{35}F'/\mu_7$ is the smooth resolution of $F_{35}/H$; alternatively, Weil descent of $(\pi_*\mathcal L)^H$.
  \item A new \emph{top functional} closes the piece: $z\mapsto\pi\cdot z_{A_0}\bmod\pi$ detects the carry depth $v_\pi(y_{A_0})=-1$.
  \end{itemize}
\end{itemize}

\emph{What is first, and what is not.} $X^4_{35}$ is \emph{not} the first degree whose indecomposable Hodge classes are closed integrally at every prime. $X^4_{12}$ ($360$ fully indecomposable Hodge characters), $X^4_{14}$ ($180$) and $X^4_{20}$ ($20\,880$) were closed before (Theorems A and G); here \emph{fully indecomposable} means no zero sub-sum of size $2$ or $3$, and the pair-free counts are $3\,570$, $5\,040$, $40\,320$. What is first is the closure of a \emph{mixed} Aoki piece behind the socle wall (Lemma~\ref{lem:zocalo}), by a bridge cycle that comes from a divisor on a quotient of the Fermat surface.

\section{The family $X^4_{5\ell}$, $\ell\ge7$ prime}\label{sec:familia21}
The closure of $X^4_{35}$ at $7$ is one structural law for the whole family $35,55,65,85,\dots$ of degrees $5\ell$, $\ell\ge7$ prime. This section states the chain link by link, each with its readers.

\subsection{The bridge for every $\ell$}
\emph{Two readers; the second with its own Pl\"ucker geometry of all pairs, certificates at $\ell=5,\dots,23$, and exact norms at $9$ primes.}
\begin{itemize}\itemsep1pt
\item \emph{Lemma DP.} The decisive test of $X^4_{5\ell}$ at $\ell$ lives on the $3\ell^2$ lines of the prime-degree surface $X^2_\ell$. For $\pi:y\mapsto y^5$ one has $\pi_*\pi^*=125$, an $\ell$-unit; this is the surface case of the lossless covers (hypothesis and proof in \S\ref{sec:pruebas22}).
\item \emph{The parallelogram lemma.} $B_1+B_2\in\ell L$, because the quadric sections $R_1(k)+R_3(k)$ equal $2h$; the square shadows $(a+b)^2$, $(a-b)^2$ of the two heads lose their cross term (statement with its symbols and proof in \S\ref{sec:pruebas22}). The same polarization identity $(k-l)^2+(k+l)^2=2k^2+2l^2$ gives the common quadratic relation of the counting Lemma~C of our preprint \cite{WMDL}; here it is used integrally.
\item \emph{The top functional.} $v_\pi\bigl(\sum_{j=0}^{\ell-1}j^k\zeta^j\bigr)=\ell-1-k$ for $1\le k\le\ell-1$ (the sum is $0$ for $k=0$). The $A_0$-part of the transported class is an $\ell$-adic unit times $\ell^{-1}\pi\sum_jc_j\zeta^j$, with weights $c_j$ quadratic in $j$ (leading coefficient $1/2$), so $v_\pi(y_{A_0})=-(\ell-1)+1+(\ell-3)=-1$ for every prime $\ell\ge7$, and $y_\ell$ reaches the top of the glue. Here $\pi=1-\zeta$, and an $A_0$-part $f(L_0)$ is written as $\sum_kf(k)\zeta^k$. In this scale $L_{A_0}=(\pi)$, $\sigma_0=1$ and $\Theta_\ell$ has valuation $-1$, while $L_R$, $L_{A_1}$ and $\sigma_1$ have no $A_0$-part. So $z\mapsto\pi z_{A_0}\bmod\pi$ is $0$ on $L_R+L_{A_0}+L_{A_1}$ and on the radical $\langle\sigma_0,\sigma_1\rangle$, but not on $\Theta_\ell$, which generates the glue. It isn't $0$ on $y_\ell$ either, so $y_\ell$ generates the glue too.
\end{itemize}
The bridge alone closes no new cell: each degree needs the links 8--11 below (the numbers are labels of the chain at the end of this section). The descent and the normalisation of $\Theta_\ell$ for $\ell\ne7$ are printed in \S\ref{sec:pruebas22}.

\subsection{The yenka piece for every $\ell\ge7$}
\begin{itemize}\itemsep1pt
\item \emph{Link 8 (two readers).}
  \begin{itemize}\itemsep0pt
  \item Lemma~Y8: the glue of the yenka piece is cyclic and generated by the carry, $(T_h-1)\Theta\equiv-a_0(h)\sigma_0+a_1(h)\sigma_1$ modulo built classes ($\sigma_0,\sigma_1$ as in \S\ref{sec:pruebas22}). Measured $8$ of $8$ at $X^4_{35}$ at $7$ with the Nakayama test of \S\ref{sec:open}. The proof for every $\ell\ge7$ is printed in \S\ref{sec:pruebas22}.
  \item Lemma~Y: in the character-function model the reached world $V_R$ is the space of zero-$x_1$-fibre-sum functions of $(x_1,x_2,x_3)$, i.e.\ monomials of $x_1$-degree $\le\ell-2$. Each head world $V_{A_j}$ is spanned by the powers $(a_j\cdot x)^k$, $k\le\ell-2$. The glue is exactly $3$: the constants overlap twice (the socle glues) and the linear carry once (proof in \S\ref{sec:pruebas22}).
  \item A second code ($\delta$-basis) gives deficit $3,3,3$ at $X^4_{35}$ at $7$, $X^4_{55}$ at $11$, $X^4_{65}$ at $13$ (predictions stated before the runs, all confirmed). The lemma holds for $\ell\ge7$, not $\ell\ge5$.
  \end{itemize}
\item \emph{(H2): one plane fills the reached world (one reader, with a pencil check; measured exactly at $X^4_{35}$ at $7$).}
  \begin{itemize}\itemsep0pt
  \item $L_R$ is cyclic, with top monomial $x_1^{\ell-2}x_2^{\ell-1}x_3^{\ell-1}$.
  \item The top coefficient of $f$ is $-\sum u_1\bar f(u)$ (the one-variable rule $c_i=-\sum_{x\in\F_\ell}x^{\ell-1-i}f(x)$ for $1\le i\le\ell-1$, with $0^0=1$; at $i=0$ the sum is $-(c_0+c_{\ell-1})$, and $c_0=f(0)$).
  \item A yenka plane is, up to a unit scalar, $(T^s-T^{s'})\otimes(T^t-\omega T^{t'})\otimes(T^r-\omega'T^{r'})$, with $s-s'\equiv\pm1$ in the coordinate $g_0-g_1$, and $\omega,\omega'\ne1$ fifth roots of unity (from the pairs with labels $1,4$ and $2,3$). The last two factors are units of the group ring, because $1-\omega$ and $1-\omega'$ are $\ell$-units. So the top is $-(s-s')(1-\omega)(1-\omega')\not\equiv0$.
  \item On the $20$ real generators of the classes of \S7 at $X^4_{35}$ at $7$: the $12$ with top $\neq0$ fill $R$ alone ($294$), and the $8$ with top $0$ stay at $42$. All $20$ are rank-one tensors.
  \end{itemize}
\item \emph{Link 9 (A3): Aoki's class fills each head} (two readers, by pencil). The component of Aoki's cycle $Y_j$ (\cite{Aok87}, $p=5$, $d=\ell$, head at position $j$) in the yenka piece is $u\cdot g_j$, with $g_j=(\delta_0-\delta_1)\circ(a_j\cdot x)$ and $u$ an $\ell$-adic unit of the head block.
  \begin{itemize}\itemsep0pt
  \item Its support is one cone, so it lies in the head lattice: the augmentation ideal along $a_j\cdot x$, free of rank one over $\Z_\ell[\zeta_5,\zeta_\ell]$, generated by $g_j$.
  \item Its norm is $|\hat\psi(a)|^2=c\,|G|\,\Pi(a)$ with $c=\ell^3$, $|G|=(5\ell)^5$ and $\Pi(a)=\prod_i(1-\zeta_m^{a_i})=|1-\zeta_\ell^a|^2$ (the product telescopes). So $v_\ell=8+2/(\ell-1)$, which is also the valuation of $|\hat g_j|^2$. The quotient $q=\hat\psi/\hat g_j$ is integral at every prime above $\ell$ (first sub-bullet), and $v(q\bar q)=0$; so $v_{\mathfrak p}(q)=v_{\bar{\mathfrak p}}(q)=0$ at every $\mathfrak p\mid\ell$. For $\ell\equiv1\bmod5$ the four primes over $\ell$ in $\Q(\zeta_5)$ are exchanged in pairs by complex conjugation, and this integrality is what the argument needs; for $\ell\equiv4\bmod5$ each of the two primes is fixed by conjugation.
  \item Hence the head input used at $X^4_{35}$ at $7$ is Aoki's class up to a unit, at every $\ell\ge7$.
  \end{itemize}
\item \emph{(C3): nothing else lives in the piece} (two readers; measured by two codes at $\ell=7,11,13,17,19$). The Hodge characters of the yenka piece are exactly the $\ell^2(\ell-1)$ dancers and the $2(\ell-1)$ characters of the two heads $w\cdot(1,-5,1,1,1,1)$, $w\cdot(-5,1,1,1,1,1)$; so $|H|=(\ell-1)(\ell^2+2)$.
  \begin{itemize}\itemsep0pt
  \item The criterion: with $H(t)=\sum_i\langle t\alpha_i/m\rangle-3$, an odd function on $(\Z/m)^\times$, Hodge $\iff H\equiv0\iff\sum_t\chi(t)H(t)=0$ for every odd $\chi$ mod $5\ell$.
  \item Write $y_{(k)}$ for the $\ell$-part at the coordinate whose $5$-part is $k$. The primitive odd $\chi=\chi_5\psi$ with $\chi_5$ of order $4$ ($\psi$ even, non-trivial) give $\bar\psi(y_{(1)})=\bar\psi(y_{(4)})$ and $\bar\psi(y_{(2)})=\bar\psi(y_{(3)})$; since $\F_\ell^\times/\pm1$ has at least three elements for $\ell\ge7$, $y_{(4)}=\pm y_{(1)}$ and $y_{(3)}=\pm y_{(2)}$. With $\chi_5$ the Legendre symbol they leave the dancer shape or the all-equal shape ($B_{1,\chi}\neq0$).
  \item The imprimitive odd $\psi$ give, on the all-equal shape $y_{(k)}=u$ with $s_i=y_i/u$, $\bar\psi(s_0)+\bar\psi(s_1)=1-\bar\psi(5)$; so $[s_0]+[s_1]+[5]+[-1]=[-s_0]+[-s_1]+[-5]+[1]$ in $\Z[\F_\ell^\times]$ and $\{s_0,s_1\}=\{1,-5\}$ ($\ell\nmid30$). On the dancer shape they give $y_1=-y_0$. The odd characters of conductor $5$ give no further condition on these two shapes.
  \end{itemize}
\item \textbf{Theorem (the yenka piece).} For every prime $\ell\ge7$ the yenka piece $(0,0,1,2,3,4)$ of $X^4_{5\ell}$ is integrally filled at $\ell$ by the base, Aoki's two head classes and $y_\ell$ (links 8, (H2), 9, (C3), the top functional, and the descent in \S\ref{sec:pruebas22}). So $\Theta_\ell$ lies in the algebraic lattice at $\ell$.
\end{itemize}

\subsection{The other pieces at $\ell$, and the side of $5$}
\begin{itemize}\itemsep1pt
\item \emph{Link 10, the other piece types at $X^4_{5\ell}$ at $\ell$} (two readers). Up to units and permutations there are fourteen $5$-types, the same for every $\ell$, and six of them carry Hodge characters (the frame, \S\ref{sec:pruebas22}): $000000$, $000014$, $001144$, $001234$ (the yenka), $111444$, $112344$.
  \begin{itemize}\itemsep0pt
  \item \emph{The census} (pencil for $\ell\ge11$, by odd characters in $\Z[\F_\ell^\times]$; census by two codes at $7,11,13$). In the five non-yenka types every Hodge character is pair-decomposable. The worlds are the pairings: $15$, $3$, $2$, $6$, $2$ of them. The counts are $5(\ell-1)(3\ell^2-15\ell+20)$, $3\ell(\ell-1)(\ell-2)$, $\ell(\ell-1)(2\ell-1)$, $\ell(6\ell^2-9\ell+4)$, $\ell^2(2\ell-1)$.
  \item \emph{One plane fills each world}, as in (H2): each world lattice is cyclic, a plane is a tensor product of pair factors, those with a non-zero $5$-label are units of the group ring, and its top coefficient is non-zero. For $000000$ at $\ell$ (and the pattern $0^6$ at $5$ below) the classes come from $X^4_\ell$ (resp.\ $X^4_5$) through $y\mapsto y^5$ (resp.\ $y\mapsto y^\ell$), and $\pi_*\pi^*=5^5$ (resp.\ $\ell^5$) is a unit.
  \item \emph{Two worlds, no glue} ($001144$, $112344$; two readers). $V_P\cap V_Q$ is the space of functions invariant under $K_P+K_Q$ (with zero fibre sums along $y_0$ for $001144$, whose worlds are a plane minus a hyperplane), of dimension $|S_P\cap S_Q|$.
  \item \emph{$000014$} (one reader). Joining with the pair $(45)$ multiplies $\hat f$ at $(\beta,b,-b)$ by $m(1-\zeta^b)(c/\mu)^b$ (step (2) of the proof of Theorem~D). That is, it tensors $f$ with a factor $T^s-\omega T^{s'}$ on the pair, up to a unit scalar. Here $b$ has a non-zero $5$-label, so $\zeta^b$ has order $5$ or $5\ell$, $1-\zeta^b$ is an $\ell$-unit, and the factor is a unit of the group ring. (The glue of Theorem~B in this join is a coordinate of order $\ell$. Its fee isn't an $\ell$-unit, but it cancels.) So the type is the Hodge lattice of $X^2_\ell$ (through $y\mapsto y^5$) transported, and its planes are lines times points. By Degtyarev's theorem \cite{Deg14} the lines generate $\mathrm{Pic}$ of the Fermat surface of degree prime to $6$.
  \item \emph{$000000$} is the piece of $X^4_\ell$: the Chaise Longue \cite{CL}.
  \item \emph{$111444$, six worlds} (two codes at $7,11,13$).
    \begin{itemize}\itemsep0pt
    \item All six worlds contain the line $L=\langle(1,1,1,-1,-1,-1)\rangle$, and the form $\mu=\sum_i\lambda_{\sigma,i}$ is the same for every $\sigma$. So $\sum V_\sigma=V_L\otimes\sum V'_\sigma$, where the $W'_\sigma$ are six $2$-planes of a $4$-space.
    \item Projectively these are $3+3$ lines of the two rulings of a smooth quadric: the complete intersection $\{e_2(u)=e_2(v),\ e_3(u)=-e_3(v)\}$ of type $(2,3)$.
    \item In coordinates, $V'_\sigma$ is the space of polynomials in $z_j$ and $z_1-z_k$, with $(j,k)$ running over the six ordered pairs of $\{2,3,4\}$ and every exponent $\le\ell-1$.
    \item The graded lower bound reaches $|A'|=6\ell^2-9\ell+4$, the number of points of the union $A'$ of the six planes $W'_\sigma$ (two of opposite rulings meet in a line, two of one ruling only at $0$), at every prime $7\le\ell\le67$. In degrees $<\ell$ the sum equals the Hilbert function $1,4,6d-3$ of the complete intersection, in degree $\ell$ there is exactly one relation, and above $\ell$ there is none.
    \item So there is no glue, and the planes fill the type, \textbf{for every prime $\ell\ge7$}: the one relation in degree $\ell$ is proved for every $\ell$ in \S\ref{sec:relacion22}.
    \end{itemize}
  \end{itemize}
\item \emph{Link 11, $X^4_{5\ell}$ at $5$} (two readers, three routes).
  \begin{itemize}\itemsep0pt
  \item \emph{Purity} (Lemma P5; pencil, re-derived; measured at $7,11,13,17$). The $5$-piece with $\ell$-part $\alpha(1,1,1,1,1,-5)$ holds exactly the $5!=120$ Hasse--Davenport characters. Aoki's class, a unit times the Vandermonde vector ($c=\ell^3$), fills it. Indeed, let $T_i=1+t_i$ ($i\ne k$) be generators of $G_5$ and $\Delta=\prod_{i<j}(T_j-T_i)$, whose Fourier support is exactly the $120$ characters. Modulo $5$, $t_i^5=\sum_j\pm e_jt_i^{5-j}$, and the matrix $(\pm t_i^{5-j})$ has determinant $\pm\Delta$. So by linkage the annihilator of $\Delta$ in $\F[t_i]/(t_i^5)$ is generated by the $e_j$. The ideal of $\Delta$ has dimension $5!=120$, the rank of the lattice, so $\Delta$ generates the lattice. The transforms satisfy $|\hat\Delta|^2=5^5$ and $|\hat\psi|^2=\ell^3(5\ell)^5|1-\zeta_\ell^w|^2$, with the same valuation at every prime over $5$. As in link~9, $\hat\psi/\hat\Delta$ is integral, so it is a unit.
  \item \emph{The reached $5$-pieces.} Given the frame below, a piece depends only on the pattern of its $\ell$-part: the zeros and the multiplicities of the $\pm$-classes. The pairable patterns are $0^6$ ($X^4_5$, the Chaise Longue), $0^4a$, $0^2a^2$, $0^2ab$, $a^3$, $a^2b$, $abc$.
  \item The planes fill each pattern with no glue: a model computation at $7,11,13$, and a graded bound over $\F_5$ ($180,180,100,545,225,125$). This is one finite computation, valid for every $\ell\ge7$. There is also a pencil proof. In $0^4a$ the lines generate $\mathrm{Pic}(X^2_5)$ \cite{Deg14}, and the pair factor is a unit. The patterns $0^2ab$ and $abc$ have one world. The patterns $0^2a^2$ and $a^2b$ have two worlds and no glue, as in link~10. The pattern $a^3$ is Proposition~\ref{prop:relacion} at the prime $5$: $5\cdot109=545$.
  \end{itemize}
\item \emph{The free primes} $q\nmid5\ell$: the hypothesis $R_4=H_4$ of Theorem~F fails at $35$ and $55$, and isn't used here. The pair-decomposable characters lie in $R_4$ (proof of Proposition~\ref{lattcrit}), so the last sentence of Theorem~F fills their eigenlines. On a Hasse--Davenport character, $|\hat f|^2=\ell^3(5\ell)^5|1-\zeta_\ell^w|^2$ with $w\not\equiv0$ (its $\ell$-part), which is a $q$-unit. So $\hat f$ is a unit at every prime over $q$, and Aoki's class fills the eigenline.
\item \emph{The rational frame}: every Hodge character of $X^4_{5\ell}$ is pair-decomposable or one of Aoki's Hasse--Davenport characters with $d=\ell$.
  \begin{itemize}\itemsep0pt
  \item Pencil for $\ell\ge11$, by odd characters, for the six types that carry Hodge characters and for the eight empty ones (one reader each).
  \item Census by two codes at $35$, $55$, $65$: $543\,220$, $2\,240\,100$, $3\,759\,040$ Hodge characters, of which exactly $4\,320$, $7\,200$, $8\,640$ are Hasse--Davenport.
  \end{itemize}
\end{itemize}

\subsection{The relation in degree $\ell$: the type $111444$ for every $\ell$}\label{sec:relacion22}
\emph{Two readers; a machine check at $7,11,13,17$.}

After the common line $L$, the six worlds of the type $111444$ are the rows and the columns of a $2\times2$ table $\begin{pmatrix}a&b\\c&d\end{pmatrix}$ over $\F_\ell$. Their function spaces are the functions of $(a,b)$, $(c,d)$, $(a+c,b+d)$ and of $(a,c)$, $(b,d)$, $(a+b,c+d)$. This is the quadric grid in standard coordinates.

\begin{proposition}[no glue for every $\ell$]\label{prop:relacion}
For every prime $\ell\ge3$, the graded sum of the six spaces in $\F_\ell[a,b,c,d]$ has total dimension $|A'|=6\ell^2-9\ell+4$. Hence, for every prime $\ell\ge7$ (where every Hodge character of the type is pair-decomposable), the planes fill the type $111444$ of $X^4_{5\ell}$ at $\ell$.
\end{proposition}
\begin{proof}
The truncation $z^\ell=0$ never acts, since every exponent is $\le\ell-1$.

\emph{Degrees $D<\ell$.} By apolarity the sum is the Hilbert function of the union of the $3+3$ lines, which is the reduced complete intersection of type $(2,3)$ on a smooth quadric. So it is $1$, $4$, $6D-3$.

\emph{Degrees $D\ge\ell$.} The four monomial worlds give disjoint sets of monomials, spanning a space $M_D$ of dimension $4(2\ell-1-D)$. For the two sum worlds, the coefficient of $a^pb^qc^rd^s$ in $\sum_i\alpha_i(a+c)^i(b+d)^{D-i}+\sum_k\beta_k(a+b)^k(c+d)^{D-k}$ is
\[
(p!\,q!\,r!\,s!)^{-1}\bigl(\alpha_i\,i!(D-i)!+\beta_k\,k!(D-k)!\bigr),\qquad i=p+r,\ k=p+q .
\]
So a relation modulo $M_D$ is a solution of $a_i+b_k=0$ on a bipartite graph of columns and rows, with $a_i=0$ (resp.\ $b_k=0$) on the frontier.
\begin{itemize}\itemsep0pt
\item At $D=\ell$ the graph is complete and has no frontier, so there is exactly one relation.
\item At $D>\ell$ the monomials $a^{i-1}b^{D-i}c$ and $a^{k-1}bc^{D-k}$ put every column and every row on the frontier, so there is no relation.
\end{itemize}
The total is $5+(3\ell^2-6\ell)+(6\ell-7)+(3\ell^2-9\ell+6)=|A'|$. The graded sum is a lower bound for the true sum and $|A'|$ is an upper bound, so they are equal.
\end{proof}
\emph{Who the relation is.} It is the schoolbook carry: adding the table by rows or by columns gives the same carries,
\[
c(a+b,c+d)+c(a,b)+c(c,d)=c(a+c,b+d)+c(a,c)+c(b,d).
\]
Its part of degree $\ell$ is $-\bigl((x+y)^\ell-x^\ell-y^\ell\bigr)/\ell$, the Witt cocycle, for every $\ell$ (also measured at $7,11,13,17$). Indeed, let $f(x)=(\tilde x-\tilde x^\ell)/\ell$ mod $\ell$, a polynomial of degree $\le\ell-1$. Since $\widetilde{x+y}\equiv\tilde x+\tilde y$ mod $\ell$, their $\ell$-th powers agree mod $\ell^2$, so $c(x,y)\equiv-\bigl((x+y)^\ell-x^\ell-y^\ell\bigr)/\ell+f(x)+f(y)-f(x+y)$. This part isn't zero, so the identity above gives the only relation in degree $\ell$. The relation is integral, so it costs no glue.

\subsection{Proofs}\label{sec:pruebas22}
This subsection gives the proofs used above. Readers are as stated for each. Some letters are used by context: here $S_P$ ($P$ a family of lines) is a combination of lines, not Aoki's surface $S_k$ of \S\ref{sec:quince21}; $\pi$ is the map $y\mapsto y^5$ in Lemma~DP and $1-\zeta$ in valuations $v_\pi$; $c(a,b)$ is the carry, while $c$ alone is the Chern number of Aoki's cycle.

\paragraph{The odd-character criterion.} Let $m=5\ell$ and let $\alpha\in(\Z/m)^6$ be a character with every $\alpha_i\ne0$ and $\sum\alpha_i\equiv0$. Write $c_i=\alpha_i\bmod5$ (its $5$-label) and $y_i=\alpha_i\bmod\ell$ (its $\ell$-part). A \emph{unit} is a coordinate with both non-zero. Put $H(t)=\sum_i\langle t\alpha_i/m\rangle-3$. Then $H(-t)=-H(t)$, and $\alpha$ is Hodge iff $H\equiv0$ on $(\Z/m)^\times$, iff $\sum_t\chi(t)H(t)=0$ for every odd Dirichlet character $\chi$ mod $m$. For a unit $\alpha_i$ one has $\sum_t\chi(t)\langle t\alpha_i/m\rangle=\bar\chi(\alpha_i)S_\chi$ with $S_\chi=\sum_t\chi(t)\langle t/m\rangle$, and $S_\chi\ne0$ for primitive odd $\chi$ ($B_{1,\chi}\ne0$). For odd characters $\psi$ mod $\ell$ and $\chi_5$ mod $5$, put $S_\psi=\sum_{t\bmod\ell}\psi(t)\langle t/\ell\rangle$ and $S_5=\sum_{t\bmod5}\chi_5(t)\langle t/5\rangle$; both are non-zero for the same reason. Write $\chi=\chi_5\psi$.
\begin{itemize}\itemsep0pt
\item If $\chi_5\ne1$, a coordinate of order $\ell$ contributes $0$.
\item If $\psi\ne1$, a coordinate of order $5$ contributes $0$.
\item If $\chi_5=1$ and $\psi$ is odd, a coordinate $\alpha_i=5a_i$ of order $\ell$ contributes $4\psi(5)\bar\psi(y_i)S_\psi$, and a unit contributes $\bar\psi(y_i)(1-\psi(5))S_\psi$ (distribution relation).
\item If $\chi_5$ is odd and $\psi=1$, a coordinate of order $5$ contributes $(\ell-1)\chi_5(\ell)\bar\chi_5(c_i)S_5$, and a unit contributes $(1-\chi_5(\ell))\bar\chi_5(c_i)S_5$.
\end{itemize}
In $\Z[\F_\ell^\times]$, with $\iota[x]=[-x]$ and $[0]:=0$, the odd characters vanish on $X$ iff $X=\iota X$, and the even non-trivial ones vanish iff $X+\iota X\in\Z N$ ($N=\sum_{\F_\ell^\times}$). If $X+\iota X=kN$, comparing the sums of the coefficients gives $2\deg X=k(\ell-1)$. Below, $X$ is $X_1-X_4$ or $X_2-X_3$. In every $5$-type except $011111$, $|\deg X|\le4$, so $k=0$ for $\ell\ge11$. In the type $011111$, $|\deg X|\le5$, so $k=0$ for $\ell\ge13$. At $\ell=11$ the case $k=1$ is $X_1+\iota X_1=N$, and (L) excludes it: it gives $X_1=\iota X_1$, so $2X_1=N$, which is impossible.

Write $X_c$ for the formal sum of the $\ell$-parts at the coordinates with $5$-label $c$. The four conditions used below are:
\begin{itemize}\itemsep0pt
\item (O4): $\chi_5$ of order $4$, $\psi$ even and non-trivial, gives $X_1+\iota X_1=X_4+\iota X_4$ and $X_2+\iota X_2=X_3+\iota X_3$ ($\ell\ge11$; for the type $011111$ at $\ell=11$, together with (L));
\item (L): $\chi_5$ the Legendre symbol, $\psi$ odd, gives that the odd part of $X_1-X_2-X_3+X_4$ is $0$;
\item (I): $\chi_5=1$, $\psi$ odd;
\item (C): $\chi_5$ odd, $\psi=1$.
\end{itemize}

\paragraph{The frame: every Hodge character of $X^4_{5\ell}$ is pair-decomposable or Hasse--Davenport} (pencil for $\ell\ge11$, two readers for the six Hodge-carrying types and one for the empty types; census by two codes at $\ell=7,11,13$ and by a third at $17,19,23,29$). There are fourteen $5$-types up to units.
\begin{itemize}\itemsep1pt
\item \emph{The yenka $001234$} ((C3); two readers). Write $y_{(k)}$ for the $\ell$-part at the coordinate of $5$-part $k$.
  \begin{itemize}\itemsep0pt
  \item (O4) and (L) leave either the dancer shape $y_{(4)}=-y_{(1)}$, $y_{(3)}=-y_{(2)}$, or the all-equal shape $y_{(k)}=u$.
  \item On the dancer shape, (I) gives $y_1=-y_0$.
  \item On the all-equal shape, (I) gives $\bar\psi(s_0)+\bar\psi(s_1)=1-\bar\psi(5)$, with $s_i=y_i/u$. So $[s_0]+[s_1]+[5]+[-1]=[-s_0]+[-s_1]+[-5]+[1]$, hence $\{s_0,s_1\}=\{1,-5\}$ ($\ell\nmid30$): the two Aoki heads.
  \end{itemize}
\item \emph{$111444$} ($A$ and $B$ the label-$1$ and label-$4$ parts). (L) gives $A+B=\iota(A+B)$ and (O4) gives $A-B=-\iota(A-B)$, so $A=\iota B$: one of the six pairings.
\item \emph{$112344$}. Here $y_3=\pm y_2$. If $y_3=-y_2$, then $X_1=\iota X_4$: two pairings. If $y_3=y_2\ne0$, then $\{y_0,y_1,-y_2\}=\{-y_4,-y_5,y_2\}$, and with $\sum y=0$ this gives $4y_2=0$, impossible.
\item \emph{$001144$}. $X_1=\iota X_4$, and $\sum y=0$ gives $y_1=-y_0$.
\item \emph{$000014$}. $y_5=-y_4$, and (I) makes the four label-$0$ parts closed under negation.
\item \emph{$000000$}. Prime degree: Shioda, Aoki \cite{Aok83}.
\item \emph{The eight empty types} (one reader each).
  \begin{itemize}\itemsep0pt
  \item $000113$: (O4) kills $X_1,X_3$, and (I) needs three non-zero label-$0$ parts closed under negation, impossible.
  \item $001112$: (O4) kills $X_1,X_2$; then (C) gives $3\pm i\neq0$.
  \item $011134$ and $011224$: (O4), (L) and $\sum y=0$ force a zero at a label-$0$ coordinate.
  \item $111133$: $y=0$, a pair-free character of $X^4_5$.
  \item $111223$: (O4) gives $X_1=0$, and (O4) with (L) gives $X_2=\iota X_3$. So there are no units, or two, with labels $2$ and $3$, which cancel in (C). In both cases (C) gives $(\ell-1)\chi_5(\ell)(3\pm i)\neq0$.
  \item $011111$: $X_1=0$ forces a zero at the label-$0$ coordinate.
  \item $111124$: (O4) gives $X_2=0$, and (O4) with (L) gives $X_1=\iota X_4$. So there are no units, or two, with labels $1$ and $4$, which cancel in (C). In both cases (C) gives $(\ell-1)\chi_5(\ell)(3\pm i)\neq0$.
  \end{itemize}
\end{itemize}

\paragraph{The support and the norm of Aoki's cycle for every prime $\ell\ge7$ (two readers; a second route: $S$ times the whole section $\{e_1=e_2=0\}$ is $20\ell^4=S\cdot S-100\ell^3(\ell-1)$).} Let $S=V(e_1(u'),e_2(u'),x_k^5+\gamma\prod_{i\ne k}x_i)\subset X^4_{5\ell}$, with $u'=(x_i^\ell)_{i\ne k}$ and $\gamma^\ell=5$. \emph{Support.} The elements with $g_i=5h_i$ ($i\ne k$) and $g_k\equiv\sum h_i$ mod $\ell$ fix $S$. If a primitive character is trivial on them, then $5\mid\alpha_k$ and $5\alpha_i+\alpha_k\equiv0$. So its $\ell$-part is $w(1,1,1,1,1,-5)$, with $-5w$ at $k$ and $w\ne0$. No two entries of this add up to $0$, so by the frame the Hodge ones are the $120(\ell-1)$ Hasse--Davenport characters with head $k$. \emph{Norm.} Write $S\cdot gS=(\deg S)^2/\deg X+\sum_\alpha c_\alpha\chi_\alpha(g)$. $S$ is stable under the $S_5$ of the other coordinates, so $c_\alpha=c_w$ depends only on $w$. Let $\tau$ multiply $x_k$ by $\zeta_{5\ell}$. The surfaces $\tau^jS$, $j$ mod $\ell$, are the $\ell$ sheets. For $i\not\equiv j$, $\tau^iS\cap\tau^jS$ is the Cartier divisor $\{x_k^5=0\}$ on $\tau^iS$, of class $5h$, and the normal bundle of $\tau^jS$ in $X$ has $c_1=(5-2\ell)h$. The excess intersection formula gives $\tau^iS\cdot\tau^jS=(5(5-2\ell)-25)\cdot10\ell^2=-100\ell^3$. With $S\cdot S=(12\ell^2-10\ell)\cdot10\ell^2$ and $(\deg S)^2/\deg X=20\ell^3$, the sum $120\sum_{w\ne0}c_w\zeta_\ell^{-wj}$ is $120\ell^3(\ell-1)$ at $j=0$ and $-120\ell^3$ at every $j\ne0$. By Fourier inversion, $c_w=\ell^3$ for every $w\ne0$. The same argument, with $d$ in place of $\ell$ and $\gamma^d=(-1)^{d+1}5$, gives $c_w=d^3$ in every degree $5d$ for each $w\ne0$ mod $d$ such that the Hodge characters trivial on the stabiliser and with that $w$ are exactly the $120$ Hasse--Davenport ones.

\paragraph{Proof of Lemma~Y.} On $G_\ell$ (with $g_0=0$) the reached world is cut out by the forms $g_1$, $p=g_2-g_5$, $r=g_3-g_4$, and the head forms are $L_0=g_1+\dots+g_5$ and $L_1=L_0-6g_1$; the forms $g_1,p,r,L_0$ are independent. $V_R$ is the space of functions of $(g_1,p,r)$ with zero $g_1$-fibre sums, and $V_{A_j}$ is the space of zero-sum functions of $L_j$, i.e.\ polynomials of degree $\le\ell-2$ in $L_j$. Suppose $f_0(L_0)+f_1(L_1)+F(g_1,p,r)=0$ over $\F_\ell$. Varying $L_0$ with $g_1,p,r$ fixed shows that $F$ depends on $g_1$ alone, so $f_0(x)+f_1(x-6y)=\varphi(y)$ on $\F_\ell^2$, with $f_0,f_1,\varphi$ of degree $\le\ell-2$. If $f_1$ had degree $k\ge2$, the monomial $x^{k-1}y$ of $f_1(x-6y)$ would have coefficient $-6k$ times the leading coefficient, which is non-zero mod $\ell$, and no other term contains this monomial. Hence $f_1=a+bt$, $f_0=c'-a-bx$ and $\varphi=c'-6by$. The relations form a space of dimension $3$: two constants (the socle glues $\sigma_0,\sigma_1$) and one linear relation (the carry). So $\dim(V_R+V_{A_0}+V_{A_1})=|H|-3$, and $\dim\Gamma/\ell\Gamma=\dim\Gamma[\ell]=3$. $\blacksquare$ (Also measured at $\ell=7,11,13$.)

\paragraph{Lemma~Y8 (the glue is cyclic; every $\ell\ge7$).} Write $a_j(h)\in\{0,\dots,\ell-1\}$ for the lift of $L_j(h)$; the map $h\mapsto(a_0(h),a_1(h))$ is onto $\F_\ell^2$, because a $2\times2$ minor of $(L_0,L_1)$ is $\pm6$. $T_h-1$ multiplies the component at a character $a$ by $\zeta^{a\cdot h}-1\equiv\pi\,(a\cdot h)\cdot$unit modulo $\pi^2$.
\begin{itemize}\itemsep0pt
\item Put $M'=L_1-L_0$ and $\sigma_j=\delta[L_j=0]-\delta[M'=0]$. Both $\sigma_j$ are integral, and $\ell\sigma_j\in L_R+L_{A_j}$. Let $(T_hf)(x)=f(x+h)$. For a form $F$, $(T_h-1)$ of its lift, divided by $\ell$, is $\widetilde{F(h)}/\ell$ minus a sum of $\widetilde{F(h)}$ functions $\delta[F=k]$. Each of them is $\delta[F=0]$ modulo $L_{A_0}$, $L_R$ or $L_{A_1}$ when $F$ is $L_0$, $M'$ or $L_1$. Applying $T_h-1$ to the last term of $\Theta$ gives an element of $L_{A_0}$. Adding up, $(T_h-1)\Theta\equiv-a_0(h)\sigma_0+a_1(h)\sigma_1+c(h)(1-\ell\,\delta[M'=0])$, where $c(h)=c(L_0(h),M'(h))$, and the last term lies in $L_R$. (The reached part of $(T_h-1)\Theta$ alone isn't in $L_R$ when $M'(h)\ne0$.)
\item On a head $A_j$, where the carry has depth $-1$, it lands one $\pi$-level shallower, on the socle glue $\sigma_j$, with leading coefficient $a_j(h)$.
\end{itemize}
Let $\Gamma=L/(L_R+L_{A_0}+L_{A_1})$. By Lemma~Y, $\Gamma[\ell]$ has dimension $3$. It is spanned by $\sigma_0$, $\sigma_1$ (the constant relations) and $\Theta$ (the linear one). Also $\ell\Gamma=0$. Otherwise some $x\sigma_0+y\sigma_1+z\Theta$, with $x,y,z$ not all $0$ mod $\ell$, would reduce into $V_R+V_{A_0}+V_{A_1}$. Its part of degree $\ell$ is $z$ times a polynomial with the monomials $L_0^iM'^{\ell-i}$, $1\le i\le\ell-1$, so $z=0$. The coefficients of $L_0^{\ell-1}$ and $L_0^{\ell-2}M'$ then give $x+y=0$ and $y=0$. The head forms $(-5,1,1,1,1,1)$ and $(1,-5,1,1,1,1)$ are independent, because the minor $-6$ is an $\ell$-unit. So the differences of $\Theta$ span $\langle\sigma_0,\sigma_1\rangle$, the radical of the glue, and the glue is cyclic, generated by the carry. Measured $8$ of $8$ at $X^4_{35}$ at $7$.

\paragraph{Lemma DP (two readers).} Let $\pi:F_{5\ell}\to F_\ell$, $y\mapsto y^5$. If the weights of a combination $x$ of lines depend only on the family $P$ and on $s\bmod\ell$, with $s=5a+b$, then $x=\pi^*\bar x$, where $\bar x$ has the same weights on the lines of $F_\ell$ (they depend only on $a$ and $b$ mod $\ell$), and $x\in\ell H^2(F_{5\ell})\iff\bar x\in\ell H^2(F_\ell)$.
\begin{itemize}\itemsep0pt
\item ($\Leftarrow$) holds because $\pi^*$ is integral.
\item ($\Rightarrow$) holds because $\pi_*x=125\,\bar x$ and $125$ is an $\ell$-unit.
\end{itemize}
Since the line lattice of $X^2_\ell$ is primitive in $H^2$ (it is $\mathrm{Pic}$, \cite{Deg14}), the test is $\bar x\in\ell L(X^2_\ell)$.

\paragraph{The parallelogram lemma (three readers).} Let $\ell\ge5$ be prime and let $L$ be the line lattice of $X^2_\ell$. Put $\zeta=e^{2\pi i/\ell}$ and $r(a)=e^{\pi i(2a+1)/\ell}$. For labels $a,b\in[0,\ell)$ let $\ell_{1,a,b}=\{y_0=r(a)y_3,\,y_2=r(b)y_1\}$, $\ell_{2,a,b}=\{y_1=r(a)y_3,\,y_2=r(b)y_0\}$ and $\ell_{3,a,b}=\{y_0=r(a)y_1,\,y_2=r(b)y_3\}$. For a weight $w$ put $x_P(w)=\sum_{a,b}w(a,b)[\ell_{P,a,b}]$, and let $B_P=x_P(ab)$. Then $B_1+B_2\in\ell L$. (The labels matter: reversing one label of one family changes the sign of its $B_P$.)

\emph{Proof.} For each $k$ mod $\ell$, the quadric $\{y_2y_3=\zeta^ky_0y_1\}$ contains the lines $\ell_{1,a,b}$ and $\ell_{2,a,b}$ with $b-a\equiv k$. These are $2\ell$ distinct lines, and the quadric cuts $X^2_\ell$ in degree $2\ell$, so they are the whole section: their sum is $2h$. For fixed $a$, or fixed $b$, the $\ell$ lines of a family lie in one plane and add up to $h$. So $x_P(f(a)+g(b))=(\sum f+\sum g)h$, which is in $\ell L$ when $\sum f+\sum g\equiv0$; since $\ell\ge5$, this covers $a^2$ and $b^2$. Now $-2ab=(b-a)^2-a^2-b^2$, and squares may be reduced mod $\ell$. So $-2(B_1+B_2)\equiv\sum_kk^2\cdot2h\equiv0$ modulo $\ell L$, and $2$ is a unit. In the same way, let $R_P(k)$ be the sum of the lines $\ell_{P,a,b}$ with $a+b\equiv k$, and $R_3'(k)$ the sum of the lines $\ell_{3,a',b'}$ with $b'-a'-1\equiv k$. The quadrics $\{y_0y_2=c\,y_1y_3\}$ and $\{y_1y_2=c\,y_0y_3\}$ give $R_1(k)+R_3(k)=2h$ and $R_2(k)+R_3'(k)=2h$. So $2B_1\equiv-x_3(u^2)$ and $2B_2\equiv-x_3(v^2)$, with $u=a'+b'$ and $v=b'-a'-1$, and hence $B_1\equiv-B_3$ and $B_2\equiv B_3$ modulo $\ell L$. This is the parallelogram: the cross terms of $u^2$ and $v^2$ cancel.

The convention-free content: $B_1,B_2,B_3$ span at most one line in $L/\ell L$ (proved above for every $\ell\ge5$), and they are non-zero (measured at $\ell=7,11,13$). This is Lemma~C of \cite{WMDL}, used integrally.

\paragraph{The class and the construction at $X^4_{35}$ at $7$ (definitions).}
\begin{itemize}\itemsep1pt
\item \emph{The class.} On $G_7$ with coordinates $g_1,\dots,g_5$ ($g_0=0$), put $L_0=\sum g_i$ (head $0$), $L_1=L_0+g_1$ (head $1$) and $M=g_1$ (the dancer line). Then
\[
\Theta_{\rm yenka}=c(L_0,M)-3\,\delta[L_0=0],\qquad c(a,b)=(\tilde a+\tilde b-\widetilde{a+b})/7\in\{0,1\},
\]
the schoolbook carry with lifts in $\{0,\dots,6\}$. It is the same carry as the relation of \S\ref{sec:relacion22}.
\item \emph{The surface side.} The lines of $F_{35}=X^2_{35}$ come in three families, with labels $(a,b)\in(\Z/35)^2$. With $r(a)=e^{\pi i(2a+1)/35}$ they are $\{y_0=r(a)y_3,\,y_2=r(b)y_1\}$ for $(03|12)$, $\{y_1=r(a)y_3,\,y_2=r(b)y_0\}$ for $(02|13)$ and $\{y_0=r(a)y_1,\,y_2=r(b)y_3\}$ for $(01|23)$. The $k$-th power of the generator of $H=\langle(y_2,y_3)\mapsto(\zeta_7y_2,\zeta_{35}y_3)\rangle$ moves the labels of the first two families by $(a,b)\mapsto(a-k,b+5k)$, so their orbits are labelled by $s=5a+b\in\Z/35$. (It moves those of $(01|23)$, which isn't used, by $(a,b)\mapsto(a,b+4k)$.) Put $j=4s\bmod7$ and let $\mathrm{sheet}_j$ be the sum of the five orbits, of $35$ lines each, with this $j$. Then
\[
Q_P=\sum_ja_j\,\mathrm{sheet}_j\ (a_j=j(j-5)/2),\qquad S_P=\sum_jj\,\mathrm{sheet}_j,
\]
with $P=(03|12)$ for head $0$ ($Q_0,S_0$) and $(02|13)$ for head $1$ ($Q_1,S_1$).
\item \emph{The map.} Send a point of $T$ to $(x_0:x_1:\sigma:\rho)$, with $\sigma=x_2^7+x_3^7+x_4^7+x_5^7$ and $\rho=x_2x_3x_4x_5$. On $T$, Newton's identities in $u_2,\dots,u_5$ give $p_5=e_1^5-5e_1e_4=\sigma^5-5\sigma\rho^7$, so $T\to\Pi=\{5\sigma\rho^7=x_0^{35}+x_1^{35}+\sigma^5\}\subset\PP(1,1,7,4)$, and $\Pi$ is birational to $F_{35}/H$ through $(y)\mapsto(y_0,y_1,y_2^7,c_3y_3^5/y_2)$, $5c_3^7=-1$.
\end{itemize}

\paragraph{The descent and the normalisation for every $\ell$ (two readers).} For every prime $\ell\ge7$, use the definitions above with $7$, $35$ replaced by $\ell$, $5\ell$. So $T=X\cap\{e_2(u_2,\dots,u_5)=e_1(u_2,\dots,u_5)^2\}$ with $u_i=x_i^\ell$, and $\Pi=\{5\sigma\rho^\ell=x_0^{5\ell}+x_1^{5\ell}+\sigma^5\}\subset\PP(1,1,\ell,4)$ is birational to $F_{5\ell}/H$ through $(y_0,y_1,y_2^\ell,c_3y_3^5/y_2)$, $5c_3^\ell=-1$: the map is $H$-invariant, and a general point of $\Pi$ has $5\ell=|H|$ preimages ($y_2^\ell=\sigma$, $y_3^5=\rho y_2/c_3$). Put $L_0=\sum g_i$, $L_1=L_0-6g_1$, $M'=L_1-L_0$ (at $\ell=7$, $M'=g_1$) and $\Theta_\ell=c(L_0,M')-\frac{\ell-1}2\delta[L_0=0]$. Fix a unit $\kappa$ mod $\ell$ ($\kappa=4$ at $\ell=7$) and put $j=\kappa s$ mod $\ell$. Let $a_j\in\Z$ be given mod $\ell$ by one quadratic polynomial in $j$ with leading coefficient $1/2$, the same on both heads, and let $x=\sum_ja_j(\mathrm{sheet}_j^{(03|12)}+\mathrm{sheet}_j^{(02|13)})$. (At $X^4_{35}$ at $7$ the extra $3S_0$ is linear in $j$, so it lies in $7L$.) By Lemma~DP, $x=\pi^*\bar x$ (here $\pi$ is the map $y\mapsto y^5$; in $v_\pi$ it is $1-\zeta$). Modulo $\ell L(X^2_\ell)$ the terms of $\bar x$ in one label vanish, and the cross term gives $\bar x\equiv5\kappa^2(B_1+B_2)\equiv0$. So $D=x/\ell=\pi^*(\bar x/\ell)$ is an integral combination of lines, and its class is $H$-invariant (at $X^4_{35}$ at $7$ this gives $q=1$).

Let $p:F_{5\ell}\to F_{5\ell}/H$ be the quotient map. $H$ is cyclic, so the line bundle $\mathcal L$ of $D$ has an $H$-linearisation. The reflexive sheaf $(p_*\mathcal L)^H$ gives a Weil divisor class $\beta_0$ with $p^*\beta_0=D-a[y_3=0]$, $0\le a<5$: the mirror of $\mu_5$ is the only curve with non-trivial inertia. Take $\beta_0$ to $\Pi$. The surface $\Pi$ is normal, and its only singular point is $P=(0:0:0:1)$. The map $(F_{5\ell}/H)\setminus\{y_2=0\}\to\Pi\setminus\{\sigma=0\}$ is finite and birational, so it is an isomorphism. The curve $\{y_2=0\}$ goes to $P$, and $\{\sigma=0\}$ is the union of the curves $E_\varepsilon=\{x_0=\varepsilon x_1,\ \sigma=0\}$, $\varepsilon^{5\ell}=-1$. So $\beta_0$ gives a class $\beta$ on $\Pi$, unique up to integral combinations of the $E_\varepsilon$. Let $\Gamma_s$ and $\Gamma'_s$ be the images of the orbits $s$ of $(03|12)$ and $(02|13)$. Since $p_*$ of an orbit is $5\ell$ times its curve and $p_*[y_3=0]=\ell\{\rho=0\}$, in $\mathrm{Cl}(\Pi)\otimes\Q$ we have $\beta=\frac1\ell\sum_sa_{\kappa s}(\Gamma_s+\Gamma'_s)-\frac a5\{\rho=0\}+\sum_\varepsilon e_\varepsilon E_\varepsilon$ with $e_\varepsilon\in\Q$. Another linearisation changes $\beta$ only by integral combinations of $\{x_0=0\}$, $\{\rho=0\}$ and the $E_\varepsilon$, so it doesn't change the $A_0$-part. One can choose it with $a=0$. $T$ is a threefold. Over a point of $\Pi$, $e_1=\sigma$, $e_2=\sigma^2$ and $e_4=\rho^\ell$ of $(u_2,\dots,u_5)$ are fixed and $e_3$ is free, and for fixed $(e_1,\dots,e_4)$ the fibre is finite. So $T\to\Pi$ has fibres of dimension $1$, its base locus is finite, and no surface of $T$ is contracted to a point. So every component of $T$ dominates $\Pi$. Let $T^\circ$ be $T$ without the base locus and the fibre over $P$. Divisors on the regular part of $\Pi$ are Cartier, so their pull-backs to $T^\circ$ are Cartier, and principal divisors stay principal. Since $\dim(T\setminus T^\circ)\le1$, $\mathrm{CH}_2(T)=\mathrm{CH}_2(T^\circ)$. So the pull-back (the closure over the regular part of $\Pi$) is a homomorphism $\mathrm{Cl}(\Pi)\to\mathrm{CH}_2(T)$, and followed by $\mathrm{CH}_2(T)\to\mathrm{CH}^2(X)$ it gives an integral algebraic class $y_\ell$ on $X$. The correction terms have no $A_0$-part: the pull-back of $\{\rho=0\}$ is a multiple of $h^2$, and the curves $\{x_0=\varepsilon x_1,\ \sigma=0\}$ pull back to cones fixed by the translations with $g_0=g_1$ and the other $g_i=0$. So their characters have $\alpha_0+\alpha_1=0$, but on $A_0$ the $\ell$-part of this sum is $-4w\ne0$. Here $\Gamma_s=\{\sigma=\theta x_1^\ell,\ x_0^5=Cx_1\rho\}$, where $\theta^5=-1$ and $C^\ell=5\theta$; the $5\ell$ pairs $(\theta,C)$ correspond to $s$. For $\Gamma'_s$, exchange $x_0$ and $x_1$. Each $\Gamma_s$ pulls back with multiplicity one to $S_s=V(\sigma-\theta x_1^\ell,\ e_2-\sigma^2,\ x_0^5-Cx_1\rho)$, a translate of Aoki's cycle with head $0$. A translation with $5g_0-g_1\equiv1$ mod $5\ell$ and $g_2=\dots=g_5=0$ takes $S_s$ to $S_{s+1}$, and its value at $(-25t,5t,\dots)\in A_0$ is $\zeta_\ell^{-t}$. So the five terms with the same $j$ are equal on the $A_0$-characters of the yenka piece (where $\alpha_1\equiv0$ mod $5$), the only ones used. The pull-back of $\Gamma'_s$ is fixed by $(g_0,g_1)=(5,1)$ (the other $g_i=0$), whose value there is $\zeta_\ell^{-24t}\ne1$, so it has no $A_0$-part. With link~9, the $A_0$-part of $y_\ell$ is a unit times $\ell^{-1}\pi\sum_ja_j\zeta^j$, with $\zeta$ a primitive $\ell$-th root of unity. This is the one used in the top functional, with $c_j=a_j$. Changing the $a_j$ by multiples of $\ell$ adds valuation at least $\ell-1$ to the sum, so $v_\pi$ doesn't change. It is $y_\ell$ that fills the piece, and then $\Theta_\ell$ is algebraic modulo the same classes. The local facts are:
\begin{itemize}\itemsep0pt
\item On $F_{5\ell}/\mu_5$, in the coordinates $(y_2,y_3^5)$ at the $5\ell$ points $y_2=y_3=0$, the element $(\xi^5,\xi)$ of $H=\langle(\zeta_\ell,\zeta_{5\ell})\rangle$, with $\xi$ a primitive $\ell$-th root of unity, acts by the scalar $\xi^5$. So these are the points $\frac1\ell(1,1)$ of $F_{5\ell}/H$, and their exceptional curves give the $E_\varepsilon$.
\item On the section $\{\sigma=\theta x_1^\ell\}$ of $T$, with $\theta^5=-1$, the equation of $X$ is $x_0^{5\ell}=5\theta(x_1\rho)^\ell$. So the section, of degree $(5\ell)(2\ell)(\ell)=\ell\cdot10\ell^2$, is the sum of $\ell$ Aoki sheets of degree $10\ell^2$, each with multiplicity one. Exchange $x_0$ and $x_1$ for head $1$.
\end{itemize}

\subsection{The chain}
\begin{center}\small
\begin{tabular}{lll}
link & statement & readers\\\hline
bridge & Lemma DP, parallelogram lemma, top functional & 2\\
descent & from $D$ to $y_\ell$ and its $A_0$-part, every $\ell\ge7$ & 2\\
8 & the yenka glue is exactly $3$ and cyclic & 2\\
(H2) & one yenka plane fills the reached world & 1 (pencil) + $X^4_{35}$ at $7$ measured\\
9, (C3) & Aoki's class fills both heads; nothing else in the piece & 2 (pencil) + two codes at five primes\\
10 & the other piece types at $\ell$ & 2 or 1 by type; $111444$ two, every $\ell$ (\S\ref{sec:relacion22})\\
11 & the side of $5$: purity & 2\\
 & \quad the six patterns, $\ell$-free & two codes\\
 & \quad Aoki's class fills the pure piece & 1 $+$ the $X^4_{35}$ at $5$ detector\\
frame & pair or Hasse--Davenport & pencil $\ell\ge11$ + census by two codes\\
\end{tabular}
\end{center}

\medskip\noindent\phantomsection\label{thm:familia}\textbf{Theorem 5$\ell$ (the family $X^4_{5\ell}$).} \emph{For every prime $\ell\ge7$, the Fermat fourfold $X^4_{5\ell}$ satisfies the integral Hodge conjecture at every prime (given Pham's theorem and \cite[Thm.~2.2]{DS16}, as in Theorem~F, and our Chaise Longue theorem \cite{CL} for the type $000000$).} \medskip
\emph{Readers.} The links have one or two readers each, as in the table; the step from $7$ to every $\ell$ (the descent) has two. The frame is also checked by census at $\ell=7,11,13,17,19,23,29$, and the bipartite count of \S\ref{sec:relacion22} was re-run at every prime $\ell\le101$.

\section{Verification}\label{sec:ver}

\paragraph{Two readers.} The first computation (15 October 2026) used Gr\"obner bases in each piece and random lower bounds, with pushes computed modulo three primes and rebuilt by Chinese remaindering. The second (16 October 2026) was done by a separate instance with no access to the first engines: a different engine (exact closure under translations in coordinates of a basis of each piece of $\Lambda_X$, bit-packed over $\F_2$, no Gr\"obner bases), the periods and Villaflor's formula re-implemented, Pham's form for the normalization, and Lemma~\ref{lattice}, Theorem~C and the case $r=s=2$ of Theorem~B re-derived by pencil. It reproduced every number of the table for $m=6,10,12$, the controls, Theorem~E (by Smith form) and part of Proposition~\ref{propBFLV}; it did not redo $m=8,9$ (one piece of $32\,768$ and $59\,049$ entries did not fit its method in $1.2$\,GB). Four of its checks were re-run by the auditor of the project with its own scripts; the output was identical line by line.

\paragraph{The degree $14$.} The degree $14$ was added in version~2 (17 October 2026). It was computed by a third instance, with an adaptation of the engine that computes the pushes inside each piece (\S7.1, step~3), in one residue field of $\Phi_7$ at $p=2$ and in the eigenspaces of the scaling at $p=7$, and read cold by a fourth, which wrote its own engine (the rational pieces in $\Z[\zeta_7]$ at $p=2$, exact closure at $p=7$, exact membership over $\Z$) and reproduced every number; the two share only Lemma~\ref{lattice} and Theorem~B. The hypothesis of Lemma~\ref{free} for $m=14$ was checked by three separate programs; one of them is in the archive. Five runs of the reader were repeated by the auditor of the project with the reader's own scripts; the output was identical. The engines and logs of the degree $14$ are in the second archive of this deposit, \texttt{heavy-sack-computations-m14.zip}.

\paragraph{The record.} The engines (Python, NumPy, Sage) and the logs of every run are in the supplementary archive of this deposit: for each run, the estimate written before it, the expected result, and the last line written by a watchdog that kills any run above $1.2$\,GB or $600$\,s ($1\,200$\,s since 22 October 2026). The largest run of Theorem~A took $242$\,s and $1.2$\,GB.

\begin{sloppypar}\paragraph{Theorem F.} The engines \texttt{paso23\_primos\_libres.py} (phrases, glue splits, jugs) and \texttt{paso23b\_compuerta.py} (independent closure over all Hodge multisets) and their logs are in the record; every run under the same watchdog; the largest completed run took $251$\,s and $0.41$\,GB ($m=52$), and the runs for $m=48,50,54,56,60,63$ were killed at $600$\,s. Theorem~F has two readers: its writer, and a cold reader who re-derived every step, checked the constants of (J) and (D) numerically in direct space for $m=3,4,5$, and found Proposition~\ref{lattcrit}. The second engine for Proposition~\ref{lattcrit} is \texttt{paso24\_red\_sigma.py} (all $m\le64$ in $137$\,s, $0.26$\,GB). These engines and logs are in the third archive of this deposit, \texttt{heavy-sack-computations-free-primes.zip}.\end{sloppypar}

\paragraph{Theorems G and H.} Each surface was built by a separate instance and read cold by a further instance with its own programs, which read its class by a second route (\S\ref{sec:open}): $X^4_{44}$ at $2$ by one reader, which rebuilt the inventory of the open pieces with its own engine and read the four classes without periods; $X^4_{20}$ by two (one for the trope $T$, one for $Z_9$ and $Y_N$). Sections~\ref{sec:open}--\ref{sec:44} were then read cold by a further instance, which checked every identity, inclusion, degree and count with its own code; its corrections are applied (the field of the missing part at $20$, the second reading route, the number $12$ at $m=52$, undefined symbols). A later reader re-ran engines of these readings byte for byte. The engines, logs and data files of every reading are in the fourth archive of this deposit, each with its md5.

\paragraph{$X^4_{15}$, Theorems 35 and $5\ell$.} Each link of \S\S\ref{sec:quince21}--\ref{sec:familia21} gives its readers; the step from $7$ to every $\ell$ (the descent of \S\ref{sec:pruebas22}) has two. Their new text was read cold before release by a further instance, which also read the cell $X^4_{35}$ at $5$. All these computations were made after the tool defect below had been found and fixed.

\paragraph{A defect of the tools.} Sage computes wrong products and ranks for matrices over $\F_{p^d}$, $p$ odd, $p^d\le255$, when the field is built with a modulus other than the Conway polynomial. Characteristic~$2$ and prime fields are not affected; Theorems~G and~H work at $2$ and, for $m=20$ at $5$, over $\F_5$. The published cell $X^4_{12}$ at~$3$ was computed over $\F_9$ with the cyclotomic modulus; it was recomputed with the Conway field and a root of the cyclotomic polynomial in it: $528$ of $528$ pieces, identical. \emph{No published result changed.}

\section*{Provenance, priority and use of AI}\label{sec:prov}
The work was done for the author by Claude (Anthropic), an AI system, in sessions from 15 October 2026 on (versions 1--3 on 15--17 October, version~4 in October and November): the choice of degrees after a search of the literature, the reduction to lattices, the computations, the proofs of Theorems~B--D, and the work on the degree $44$. The author chose the problem and steered the work; several constructions, among them the half-pushes of Section~4, started from images he proposed. Theorems~B and~D were read cold by a separate instance with no access to the working notes; Theorem~A, Theorems~C and~E and the degree-$44$ counts by a second one, which also searched the literature again; the degree $14$ by a third, which wrote its own engine and searched the literature for it; Theorem~F by a fourth. No human expert has read the proofs. The author takes responsibility for the paper.

To the best of our knowledge, after a search of arXiv, zbMATH, BASE, HAL, Semantic Scholar, OpenAlex, MathOverflow, Zenodo and the Hexagon preprint server, and of the works citing \cite{BFLV}: the integral Hodge conjecture for Fermat fourfolds was known for $m\le5$ \cite{AMV}, and for $m=6$ with $\Z[1/6]$ \cite{BFLV}; the rational inductive structure is due to Shioda and Katsura \cite{SK79,Shi79}, the join construction to Duque Franco and Villaflor \cite{DFV}, the rational descent to Aoki, and the pull-back from weighted Fermat varieties appears as the ``lift'' of \cite[Def.~3.2]{MMRV}. Theorem~A, the integral transfer formula of Theorem~B, the integrality of divided pushes in Theorem~C, the integer kernel of Theorem~D, Theorem~E and Proposition~\ref{propBFLV} were not found in the literature. For Theorem~F a second search was made on 16 October 2026 (\cite{AMV,BFLV,MMRV,Bha} and the works citing \cite{AMV} read in the original): the integral statements known are single cells by computer \cite{AMV,BFLV}; the cases $m$ prime, $m=4$ and $m$ prime to $(n+1)!$ of \cite{CL}; and, for the lattice $L(X)$ of linear cycles, Degtyarev and Shimada's \cite[Cor.~1.5]{DS16}: the torsion of $H_n(X)/L(X)$ has only prime factors dividing $m$, by the same semisimplicity argument as Lemma~\ref{eigen}. Theorem~F extends this from linear cycles to all cycles reached by the four moves. Where linear cycles do not span the Hodge classes rationally ($m\ne4$ with a prime factor $\le n+1$), the statement was not found. Its rational skeleton is Shioda's condition $(P_m)$ \cite{Shi79}, whose indecomposables da Silva Jr.\ computed with Normaliz \cite{Sil21}; a glue split is a quasi-decomposition in the sense of \cite[Def.~2.4]{Sil21}, and the descent (D) is our addition. The argument is short, and an expert may consider it folklore. Some sources were not read in the original (Shioda--Katsura, Ran, Aoki, Kang).

For Theorems~G and~H (version~4) the surfaces were built by separate instances, each read cold by a further instance with its own programs, and the new text of version~4 was read cold once more before release, with its own programs for the inclusions, the degrees and the inventories at $m=20$. Rationally, the Hodge conjecture for $X^4_{20}$ is classical \cite{Shi79,Ran80}, and for $X^4_{44}$ it is due to Bhattacharjee \cite{Bha}; for $X^4_{15}$, $X^4_{35}$ and $X^4_{5\ell}$ it follows from Shioda's classes and Aoki's cycles \cite{Aok87}, and degree $35$ is treated in \cite{Pet26,Jum26}. A web search on 7 December 2026 found no other result on the integral Hodge conjecture for $X^4_{20}$, $X^4_{44}$, $X^4_{15}$, $X^4_{35}$ or $X^4_{5\ell}$.

\paragraph{Changes between versions.} Version~2 (17 October 2026, doi \href{https://doi.org/10.5281/zenodo.23435716}{10.5281/zenodo.23435716}) added the degree $14$ to Theorem~A, Lemma~\ref{scaling} with its proof, the remark crediting Degtyarev and Shimada \cite[Cor.~1.5]{DS16}, and the second archive. Version~3 (18 October 2026) added Section~\ref{sec:free}: Theorem~F, Lemma~\ref{eigen}, Proposition~\ref{lattcrit} and Corollary~F.1, with the third archive. Version~4 (7 December 2026, this version) adds Sections~\ref{sec:open}--\ref{sec:familia21}: Theorems~G and~H and Lemma~\ref{kummer}, $X^4_{15}$ (Proposition~\ref{prop:quince}), the socle wall, Theorem~35 and Theorem~$5\ell$, with the fourth archive; the old Section~9 is absorbed into Section~\ref{sec:44}; the remark after Corollary~F.1 points to \cite{PB}; Sections~1--8 are as in version~3, apart from the number $12$ at $m=52$. Theorems~G and~H were obtained in October 2026, and $X^4_{15}$, Theorems~35 and~$5\ell$ on 21--22 November 2026; internal texts containing them were timestamped with OpenTimestamps on 2 November and on 30 November 2026. No statement of versions 1--3 is withdrawn. \emph{Erratum to version~3:} in Corollary~F.1 for $m=52$ the number of lonely phrases of length $6$ is $12$, not $24$ (no statement depends on it). Version~1: doi \href{https://doi.org/10.5281/zenodo.23419700}{10.5281/zenodo.23419700}.

\paragraph{Acknowledgements.} This work was carried out with the help of AI systems, which wrote the text and the programs. The author directed the programme: he chose the problems, set the method and ordered every step. Five of his images served. Two gave a mechanism or its place: knocking on a wall with a knuckle, where a weak spot sounds hollow, was translated, before any computation, into a test that named the piece $(1,1,1,1,3,3)$ of $X^4_{20}$ at $2$ as the place to look, and the surface $Z_9$ of Theorem~G fills it; a two-component chemical wall anchor led to the construction in which the surface $Z_+$ of Theorem~H was found. Three gave the organisation of a search whose mechanism came from elsewhere: the lifts and pipes of a tall building guided the search at $X^4_{15}$ at $5$ (one cycle per coordinate); the steps of the sevillanas gave the organisation that closed $X^4_{35}$ at $7$ (three worlds, one pairing and two heads, and the carry where they cross); and the yenka, a dance of left, right, forward and back steps, organised the pieces of the whole family $X^4_{5\ell}$ (the yenka law and the yenka piece of \S\ref{sec:zocalo21}).

\end{document}